\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[textwidth=6.18in,textheight=9.23in,top=1.05in,footskip=30pt]{geometry}
\usepackage[hidelinks,colorlinks=false,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Generic Simplicity of the Scalar Laplace Spectrum on Closed Hyperbolic Surfaces of Genus at Least Three},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Spectral geometry of closed hyperbolic surfaces},
  pdfkeywords={Laplacian, Teichmuller space, hyperbolic surfaces, eigenvalue multiplicity, degeneration}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{identitylemma}{Identity lemma}
\newtheorem*{factorlemma}{Separation lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{polygonresult}{Right-angled polygons}
\newtheorem*{matching}{Boundary matching and the full mass derivative}
\newtheorem*{selection}{Selection of the limiting polygon}
\newtheorem*{finitelimit}{Finite limits of continued branches}
\newtheorem*{massestimate}{Collar mass estimate}
\newtheorem*{localization}{Localization by the branch phase}
\newtheorem*{uniqueness}{Sectorial uniqueness}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\sect}[1]{\S\ref{sec:#1}}
\newcommand{\sects}[2]{\S\S\ref{sec:#1}--\ref{sec:#2}}
\newcommand{\companion}{\href{https://github.com/zxcipo753/generic-simplicity-laplacian-spectrum-genus-two-hyperbolic-surfaces}{repository}}
\title{\LARGE\bfseries Generic Simplicity of the Scalar Laplace Spectrum\\
on Closed Hyperbolic Surfaces\\
of Genus at Least Three}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle
\vspace{-1.6em}

\begin{abstract}
For each genus $g\ge3$, the entire scalar Laplace spectrum of a generic closed hyperbolic surface is simple. The exceptional set in Teichm\"uller space is meagre and locally Lebesgue null, with Hausdorff dimension between $6g-8$ and $6g-7$. We unfold right-angled hyperbolic $(2g+2)$-gons by reflection and prove that the four boundary spectra of a generic polygon are simple and pairwise disjoint.

As alternate sides shrink proportionally toward a fixed ideal polygon, sampling each branch at its own phase shows that every limit above $1/4$ is a cusp eigenvalue, with no restriction on multiplicity. Two continuations of the collar solutions let us vary finitely many nonconstant impedances independently. A common determinant factor would then force two diagonal Green entries to agree as functions of energy. When a constant Fourier mode is present, varying the phase at a neighboring cusp precludes such agreement even if the coupling vanishes at the limiting energy. Exponentially small reflections separate the remaining pair.

For $k\ge2$ with $k(k-1)/2\le g$, every sufficiently small $\lambda>0$ occurs at a transverse $k$-fold crossing of the first positive eigenvalue on a surface with trivial isometry group. In a tetrahedral genus-three example a quarter twist splits a triple eigenvalue on two exponential scales, whereas a half twist fixes two levels.
\end{abstract}

\section{Generic simplicity and reduction to one family}\label{sec:1}

Does there exist a closed hyperbolic surface whose entire Laplace spectrum is simple?
Hillairet and Judge asked this question after their theorem on polygons \cite[Theorem~1.2]{HJ}.
Uhlenbeck's generic simplicity theorem \cite{U} allows the curvature to vary, so its exceptional set could contain the whole hyperbolic locus.

In genus three we can build a closed surface from four copies of a right-angled octagon.
We label the copies by pairs of signs and glue by reflection, reversing the first sign on alternate sides and the second on the others.
Each of the two commuting involutions allows a choice of parity.
Even reflection imposes Neumann data and odd reflection Dirichlet data, giving four boundary problems on the octagon.
If the two mixed problems share an eigenvalue, for instance, their eigenfunctions lift to orthogonal eigenfunctions of the same energy.
Thus we need the four spectra to be pairwise disjoint as well as simple.
As alternate sides shrink to cusps, a function constant across an end satisfies the Neumann seam condition, whereas the Dirichlet condition excludes this mode altogether.

Let \(\mathcal T_g\) denote the Teichm\"uller space of marked, connected, closed, oriented surfaces of genus \(g\) with curvature \(-1\).
We consider \(\Delta_X=-\operatorname{div}_X\nabla_X\) on complex scalar functions.
A set is locally null if it has Lebesgue measure zero in every real analytic chart.

\begin{theorem}\label{main}
For every integer \(g\ge 3\), the set
\[
 \mathcal E_g=\bigl\{X\in\mathcal T_g :
   \dim_{\mathbb C}\ker(\Delta_X-\lambda)\ge 2
   \text{ for some }\lambda\in\mathbb R\bigr\}
\]
is meagre and locally null. Every eigenvalue of every \(X\in\mathcal T_g\setminus\mathcal E_g\) is simple.
\end{theorem}

Analytic perturbation along lines in Fenchel--Nielsen coordinates reduces Theorem~\ref{main} to finding one example in each genus.
For genus \(g\) we replace the octagon by a \((2g+2)\)-gon.
Since four sheets meet at each vertex, every angle must be a right angle.
The almost-everywhere Dirichlet and Neumann results of \cite{HJ} need not persist under this constraint, and two of our four boundary problems are mixed.
We prove simplicity and mutual disjointness on the space of right-angled polygons itself (\sect{2}).
The unfolded surfaces form a lower-dimensional family on which even Theorem~\ref{main} alone would give no information.

The companion paper \cite[Theorem~1]{WP} proves the corresponding result in \(\mathcal T_2\) and in the three lengths of a doubled pair of pants.
Together the two theorems cover every genus \(g\ge2\).
From the genus-two argument we adapt the reflection construction, the branch estimate, the two continuations of the collar impedance and the recovery of the phases of the constant Fourier modes.
These modes, which we call the \emph{means}, also occur naturally in the study of cuspidal loci \cite{PW}.
The proofs below are independent of both preprints.

Shrinking alternate sides in genus two leaves an ideal triangle, unique up to isometry.
The octagon degenerates to an ideal quadrilateral whose shape we can vary.
The difficulty in higher genus is to choose one ideal \((g+1)\)-gon that works for every branch, \emph{before} we know any limiting energy.
We obtain it by joining triangle pieces along a path whose graph Laplacian produces as many distinct low levels as an ideal triangulation permits.
Attaining this bound also excludes a logarithm-free solution at the threshold \(1/4\) (\sects{3}{4}).
With this shape fixed we can open the external ends.

Spectral accumulation during pinching \cite{JZ} makes an ordered index a poor way to follow a coincidence.
We continue analytic branches through crossings, following Wolpert \cite{W1} and \cite[Theorems~3.4 and~4.1]{W2} on finite branch limits and above-threshold cusp localization, as well as Judge \cite[Theorem~1.2]{J}.
Hillairet and Judge \cite{HJS,HJE} compare branches on degenerating domains by asymptotic separation of variables.
For our simultaneous pinching we prove that every continued branch has a finite limit (\sect{5}).

Above \(1/4\) mere convergence gives too little information about the means (the threshold itself arises from the change of variable \(u(y)=\sqrt y\,v(\log y)\) on a cusp end, developed in \sect{4}).
If alternate sides shrink in proportion to \(e^{-T}\) and the energy is \(1/4+r(T)^2\) with \(r(T)\to r_0>0\), the common oscillatory factor is \(e^{2ir(T)T}\).
Sampling at a prescribed value of \(e^{2ir_0T}\) would require prior control of \(T(r(T)-r_0)\).
By prescribing a suitable value of \(e^{2ir(T)T}\) itself, we obtain such control from the boundary equations.
They force the limit to be a cusp eigenvalue and give \(r(T)-r_0=O(e^{-2T})\) along the selected sequence (\sect{6}).

Ji and Zelditch \cite{JiZ} related simplicity on compact surfaces to the Phillips--Sarnak conjecture for surfaces with cusps.
A limit obtained by reflection can lie in a special locus where cusp forms survive.
We allow arbitrary multiplicity of a limiting cusp eigenvalue, and the Fourier coefficient coupling two adjacent cusps may vanish there.

Even in two dimensions, testing the coupling at a single energy can miss a split.
Let \(x\) denote energy measured from the limiting level and \(d\) a boundary perturbation in the matrices
\begin{equation*}
 A_c(x,d)=\begin{pmatrix}-x-d&x^2\\x^2&c\end{pmatrix},
 \qquad c=1,2.
\end{equation*}
At \(x=d=0\) the first coordinate spans the kernel and its coupling to the second vanishes.
Eliminating the latter gives \(-x-d-x^4/c\), so the two problems first differ in degree four.
Replacing \(x^2\) by \(x^j\) for \(j>2\) postpones the distinction to degree \(2j\).
Yet at \(d=0\) the two inverses have distinct first diagonal entries as meromorphic functions of \(x\).

For the polygon the analogue of \(d\) is a change in the \emph{impedance} of a collar mode, its logarithmic derivative at a cut.
Although a single length controls every mode at that end, two continuations of the collar solutions let us vary finitely many nonconstant impedances independently in a putative identity (\sect{7}).
Up to a unit each sector determinant is affine in each of these variables separately.
Eliminating one variable from two determinants with a common factor would force equality of the corresponding diagonal Green entries \emph{as functions of energy}.

Above threshold the two powers \(y^{1/2\pm ir}\) of the cusp height span the space of mean solutions.
At each cusp an auxiliary phase parameter specifies a line in this space.
When all these parameters vanish, the two problems even across the long sides have identical limiting forms.
We vary the parameter at one cusp and observe a diagonal Green entry at its neighbor.
The two derivatives differ as functions of energy, whereas in either odd problem the derivative is zero because there is no mean.

The difference of the two even derivatives involves the square of the Fourier coefficient coupling the cusps.
At negative energies reflection expresses this coefficient as a sum over families of translates.
One family has strictly largest weight, which lets us prove that the coefficient is not identically zero.
For the finitely many modes needed to detect the cusp eigenspace, one small nonzero value of the parameter then suffices for all comparisons involving an even problem.
The impedances of the two odd problems still agree to every algebraic order in the shrinking lengths.
Exponentially small reflections at the short sides separate them (\sect{8}).

The increments in impedance vary with energy, which is why we keep track of factor multiplicities in all the analytic variables together.
When we return to geometric lengths, the same phase that dictated the sampling times also dictates the size of the contour.
Its energy derivative grows like \(T\), so in \sect{9} we compute the discriminant on a circle of radius comparable to \(1/T\).

The analytic perturbation argument bounds the Hausdorff dimension of \(\mathcal E_g\) from above.
For a lower bound we use the complete graphs with which Colbois and Colin de Verdi\`ere \cite{CCV} prescribed large multiplicities at the first positive eigenvalue.
For a triple eigenvalue in genus three the graph is a tetrahedron.
With the lengths fixed, two commuting transpositions let us follow the three levels under one twist, even where the first harmonic leaves a double level (\sect{10}).

Allowing the lengths to vary gives control of the full cluster matrix and leaves the twists free to break all symmetries.
In particular every genus \(g\ge3\) admits a codimension-two stratum of double first positive eigenvalues on surfaces with trivial isometry group (\sect{11}).
The last section asks how much of the spectrum a single twist can separate on a prescribed surface.

\subsection{A common space and the complete cluster}\label{sec:1.1}

Two features of analytic perturbation enter throughout the proof.
We must be able to follow a coincidence through crossings and to reduce the eigenvalue equation without ever dividing by the spacing between levels that might coincide.
For both purposes we use the perturbation theory of Rellich and Kato \cite[Chap.~VII]{K}.

For a local analytic family of metrics \(g_s\) on a fixed compact surface, multiplication by \((dV_s/dV_0)^{1/2}\) transports the operator to \(H(s)\) on \(L^2(dV_0)\) with common domain \(H^2\).
The quadratic forms have fixed domain \(H^1\), with the Dirichlet constraints kept fixed under pullback in a polygon sector.
In either case we have an analytic form problem with compact resolvent.

On a compact parameter interval the metric and mass form derivatives give \(|\lambda'|\le C(1+\lambda)\) along any analytic branch.
Consequently a branch stays bounded as it approaches an interior parameter, where by compactness and metric comparison only finitely many local branches meet that energy range.
Analyticity identifies the arriving branch with one of these on an interval.
A repeated germ therefore continues as a repeated germ, counting identical branches separately, and a germ common to two sectors continues in both.

Near a crossing we invert only on the complement of the \emph{whole} cluster.
At an isolated eigenvalue \(\lambda_*\), let \(P\) project on its full eigenspace, \(Q=1-P\) and \(A=H(s)-\lambda\).
Eliminating the \(Q\) equation gives
\begin{equation}\label{eq:1}
 K=PAP-PAQ(QAQ)^{-1}QAP,\qquad
 u=v-(QAQ)^{-1}QAPv,\quad v\in\ker K.
\end{equation}
On the complement the inverse at the base point is bounded from \(L^2\) to the domain, with \(L^2\) norm at most the reciprocal of the external gap.
The Neumann series preserves invertibility locally, provided we have included all the levels meeting at a crossing.
Equivalently, for finitely many nearby levels we may use the analytic contour projection and an analytic orthonormal frame along a real interval.

If a branch has constant multiplicity, then \(PH'P=\lambda'P\).
Both off-diagonal blocks vanish at the base point, so a second differentiation of \eqref{eq:1} along the branch gives
\begin{equation}\label{eq:2}
 PH''P-2PH'Q\big(Q(H(0)-\lambda_*)Q\big)^{-1}QH'P=\lambda''P.
\end{equation}
Scalarity here is independent of the orthonormal frame.

The second term in \eqref{eq:2} can reveal a split or cancel an apparent one.
The first possibility occurs for either \(b=0\) or \(b=1\) in the pencil
\[
 H_b(s)=\begin{pmatrix}0&0&s\\0&0&bs\\s&bs&1\end{pmatrix}.
\]
At \(s=0\) the first variation on the double eigenspace vanishes.
To see the split we compute the second variation \(J\) and the characteristic polynomial
\[
 J=-2\binom{1}{b}(1,b),\qquad
 \det(zI-H_b)=z\big(z^2-z-(1+b^2)s^2\big).
\]
Thus \(\|J-\operatorname{tr}(J)I/2\|_F^2=2(1+b^2)^2\), and the moving root is \((1-\sqrt{1+4(1+b^2)s^2})/2\).

Conversely, the rank-one pencil \(L(s)=(s,0,1)^t(s,0,1)\) has a two-dimensional kernel for every \(s\).
Compressing \(L''(0)\) alone gives \(\operatorname{diag}(2,0)\), exactly cancelled by the second term of \eqref{eq:2}.
Dropping a coupled mean in the collar calculation would cause the same error.

The diagonal family \(\operatorname{diag}(0,0,t-1)\) illustrates both points about crossings.
As \(t\) passes through \(1\), the repeated zero changes its position in the ordered spectrum, and the inverse on the last coordinate blows up like \(1/|t-1|\).
At the crossing all three coordinates belong in the reduction, and in following a repeated branch in \sect{5} we place no bound on its index.

We will also use \eqref{eq:1} for symmetric bounded forms from a Hilbert space to its dual.
For a Fredholm form of index zero with kernel \(V\), symmetry identifies its range with the annihilator of \(V\).
Restriction to a closed complement, tested on that complement, is therefore invertible.
Our analytic reductions are complex \emph{bilinear} after complexification, while positivity estimates use the real or Hermitian norm.

\subsection{Transfer to the marked space}\label{sec:1.2}

For a fixed pants decomposition the lengths and signed twists give a convex Fenchel--Nielsen coordinate domain \((0,\infty)^{3g-3}\times\mathbb R^{3g-3}\) \cite{B}.
Right hexagons for the pants and translations interpolated in the collars give local analytic representatives.

Suppose the spectrum is simple at one point of this domain.
No repeated germ can occur on a segment issuing from that point, since it would continue back to the initial spectrum.
All remaining coincidences on the segment are countable by local analytic labelling, countable exhaustion and isolation of zeros in one real variable.
For each consecutive pair of ordered eigenvalues the equality set is relatively closed by min--max continuity.
Polar integration from the simple point makes this set null, hence nowhere dense.
The argument applies on any convex domain of analytic parameters, and local nullity persists under changes of charts.

For the dimension bound in \sect{11} we keep track of the local equations for these equality sets.
A contour isolating a full cluster gives an analytic finite matrix in a local frame, whose discriminant cannot vanish on an open set by the preceding argument.
At a zero of order \(r\) some derivative of order \(r-1\) vanishes there with nonzero gradient.
The regular zero sets of these derivatives, indexed by countably many multi-indices, cover the discriminant locus.
A countable choice of coordinate neighborhoods for each consecutive pair thus covers the exceptional set by countably many real analytic hypersurface patches.
It remains to construct one simple point.

\section{A polygon with independently opening ends}\label{sec:2}

The octagon of genus three consists of two right-angled hexagons joined along a half cuff.
In genus \(g\) we arrange \(p=g-1\) hexagons along a path.
Three alternate sides of each hexagon are half cuffs, each of length \(\ell/2\) if the corresponding cuff has length \(\ell\).
An ideal vertex takes the place of a side of length zero.
At each of the \(p-1\) edges of the path we identify two half cuffs by an isometry matching endpoints, leaving
\[
                    3p-2(p-1)=p+2=g+1=:m
\]
external half cuffs.
We keep all internal cuffs at one length \(d>0\) and let the external half lengths \(\ell_i/2\), \(1\le i\le m\), vary independently.

At each join the two right angles at either endpoint make a straight side.
In the plane we attach the new hexagon across a supporting line, with the joining segment as the intersection of the two pieces.
The union is a convex disk since it has no reentrant corner, and ideal vertices follow by approximation.
In the resulting polygon \(P(\boldsymbol\ell)\) short sides alternate with sides called seams.
We match endpoints so that one seam runs through the entire chain.

When all external lengths vanish we obtain an ideal \(m\)-gon \(P_0\) whose shape depends on \(d\).
In genus three the joined half cuff becomes the common perpendicular between two opposite sides of the ideal quadrilateral.
Its length \(d/2\) determines the shape of the quadrilateral.
We choose \(d\) small in \sect{4} and keep it fixed throughout the subsequent limit \(\boldsymbol\ell\to0\).

As for the octagon, the four copies are indexed by \((\mathbb Z/2)^2\).
Gluing across a seam changes the first coordinate and gluing across a short side changes the second, with corresponding endpoints matched.
Both generators occur, so the surface is connected, and the parity of the coordinate sum gives an orientation.
Four right angles meet at each corner and the total area is \(4p\pi=4\pi(g-1)\).

Equivalently we double first across the seams to obtain a sphere with \(m\) geodesic boundaries, then across the boundaries.
Thus the \(\ell_i\) are actual geodesic lengths in a pants decomposition with fixed seam matchings.
Each external cuff is nonseparating because the others still connect the two halves.

The scalar problem splits orthogonally into the four character problems
\[
   E_+,\,E_-,\,O_+,\,O_- .
\]
The letters \(E,O\) indicate Neumann and Dirichlet conditions on the seams, respectively, and the signs \(+,-\) indicate the same two conditions on the short sides.
Reflection of the energy forms gives this identification even at the corners.
On \(P_0\) only the seam conditions remain, and we write simply \(E,O\).

\begin{polygonresult}
For \(m=g+1\), \(g\ge3\), outside a meagre locally null set of labelled compact convex right-angled hyperbolic \(2m\)-gons, the four spectra above are simple and pairwise disjoint.
\end{polygonresult}

For this assertion the \(m\) external and \(m-3\) internal lengths range over the full positive orthant, so the internal lengths may be unequal.
To recover the coordinates from the polygon, we distinguish the first seam and drop common perpendiculars to all seams except itself and its two cyclic neighbors among the seams.

Both feet of each shortest joining segment lie in the interiors of the seams.
Indeed, the adjacent sides at either end of a seam bound the strip of points projecting onto it, and convexity puts the opposite seam under consideration strictly inside the strip.
The perpendiculars leave the same line orthogonally and hence are disjoint.
They cut out our chain of right-angled hexagons, each determined by its three alternate lengths.

Conversely the chain realizes every such list and recovers the prescribed cuts.
The hexagon formulas and uniqueness of the perpendiculars give analytic coordinates, in which we double all measured segment lengths.

For the transfer in \sect{1.2} a single point with joint simplicity will suffice.
We can therefore impose equality of the internal lengths and look along rays in the external lengths alone.
The precise conclusion of \sects{3}{9} on these rays is as follows.

For each \(g\ge3\) there is \(d_0(g)>0\) such that for each \(0<d<d_0(g)\) there is a countable union \(Z_d\) of proper real analytic zero sets in \((1,2)^m\).
For each \(a\in(1,2)^m\setminus Z_d\), all four problems on the ray \(\ell_i=a_it\) have simple and pairwise disjoint spectra for every \(t\in(0,\infty)\) outside a countable set depending on \(a,d\).
The limit \(d\to0\) enters only in choosing the shape, before the energy of any hypothetical branch is known.

\subsection{Collar coordinates and the choice of cuts}

To compare all these surfaces on a fixed compact region, we cut each end at height \(Y\) in the conformal coordinates
\begin{equation}\label{eq:3}
  0\le x\le \tfrac12,\quad Y\le y\le \frac{\pi}{2\ell},\qquad
  ds^2=V_\ell(y)(dx^2+dy^2),\qquad
  V_\ell(y)=\frac{\ell^2}{\sin^2(\ell y)}.
\end{equation}
Here \(\ell\) is the cuff length and \(\sinh r=\cot(\ell y)\) gives the metric \(dr^2+\ell^2\cosh^2 r\,dx^2\) in distance \(r\) from the cuff.
For \(\ell=0\) the strip extends to infinity with \(V_0=y^{-2}\).
Doubling gives period one, so at a cut of the half strip the real orthonormal basis for \(dx\) has one cosine in \(E\) or one sine in \(O\) for each positive frequency \(\omega_n=2\pi n\), \(n\ge1\).
Only \(E\) has a mean.

In \sect{8.1} we shall compare a Green entry near \(\lambda_0=1/4+r_0^2>1/4\) with its values at negative energies.
The trace defining this entry must be taken at the same height throughout the comparison.
For a bounded connected open set \(\Omega\) in the \(s\)-plane containing \(s_0=1/2+ir_0\) and \([-1,0]\), we choose the external height \(Y\) large enough for \eqref{eq:7} on all of \(\{s(1-s):s\in\overline\Omega\}\).
The height may depend on \(\lambda_0\), since moving the cuts leaves the internal lengths unchanged.

\subsection{Analytic dependence of the core on the squared lengths}

For convergence away from nodes in augmented Teichm\"uller space, see Mondello \cite{M}.
Here we need analytic dependence on all squared lengths up to the fixed cuts.
The only apparent singularity in the construction comes from the position of a short perpendicular as its endpoints coalesce at infinity.

For one hexagon we consider the three outward spacelike unit normals of its seam lines in the hyperboloid model with signature \((-++)\).
Their Gram matrix has off-diagonal entries \(-\cosh(\ell_i/2)\).
It is nonsingular of the indicated signature at all lengths zero, so a frame can be chosen real analytically in the three squared lengths nearby by congruence of symmetric matrices.

For adjacent normals \(v,w\), the midpoint and a unit direction of the short perpendicular are
\[
 M=\frac{v+w}{2\sinh(\ell/4)},\qquad D=\frac{v-w}{2\cosh(\ell/4)}
\]
with the future sign for \(M\) and a choice of orientation for \(D\).
The point with coordinates \eqref{eq:3} is
\[
 \big(M\cosh((x-1/4)\ell)+D\sinh((x-1/4)\ell)\big)\csc(\ell y)
     +N\cot(\ell y),
\]
where \(N\) is the inward unit normal to the perpendicular line, the signed Lorentz cross product of \(v,w\) divided by \(\sinh(\ell/2)\).

On the face \(\ell=0\) the cross product is \(\pm(v+w)\), as is seen in the frame \(v=(0,1,0), w=(u,-1,u)\).
The inward sign cancels the \(2(v+w)/(\ell^2y)\) pole.
The even meromorphic expression thus extends analytically in all squared lengths for bounded \(y>0\), since the cancellation holds on the entire face.

The limiting charts are the disjoint cusp strips of an ideal triangle for large \(Y\).
Orthogonal strips between the adjacent seam lines run from the cuts out to their short perpendiculars.
They stay disjoint for small lengths, for example by the collar lemma on the doubled pants \cite{B}, taking \(Y\) large.

These maps near the cuts and normalized distance charts near fixed joins determine the identifications on the boundaries of the remaining compact pieces.
In Klein coordinates the seams are straight, so smooth cutoffs interpolating small displacements by convex combinations preserve the boundary conditions on the maps.
The resulting maps are \(C^1\)-close to the reference diffeomorphism and give real analytic coefficients on a fixed core, jointly in the squared lengths.

For positive fixed internal lengths one can also obtain the joined charts by reflecting a frame across the joining line with endpoints prescribed.
At positive lengths the same construction supplies the local analytic families used in \sect{1}.

\section{Boundary equations and a small-energy calculation}\label{sec:3}

A joined collar transmits data between two pieces, while an external collar imposes a boundary condition on just one.
In either case the core sees only the relation between values and normal derivatives at the cuts.
At low energy the means transmit enough information to couple the pieces by a graph Laplacian.
Their energy derivatives will also recover the mass lost in cutting off the ends.

\subsection{Matching on a compact core}\label{sec:3.1}

In the coordinates \eqref{eq:3}, a separated mode of frequency \(\omega\) satisfies
\begin{equation}\label{eq:4}
 u''=(\omega^2-\lambda V_\ell)u.
\end{equation}
Once the remote condition is imposed, the logarithmic derivative \(m_n=u'(Y)/u(Y)\) in the direction of increasing \(y\) is the \emph{impedance} of that mode.
At an infinite end we require decay in the positive modes and specify the mean line separately.
The charts below have nonzero value on the chosen line at the cut.
If that value vanishes one may retain the amplitude and impose a separate trace equation instead.

With \(j\) indexing an end and a mode, let \(h_j\) denote the corresponding trace coefficient.
Our form on the core is
\begin{equation}\label{eq:5}
 A(u,v)=\int_{\mathrm{core}}(\nabla u\cdot\nabla v-\lambda uv)\,dV
                -\sum_j m_j h_j(u)h_j(v).
\end{equation}
For a joining collar the two cuts contribute together through the \(2\times2\) map from their values to the derivatives into the collar.
By conformal invariance the boundary measure paired with these derivatives is \(dx\).

\begin{matching}
With the indicated trace charts and bounded corrections to \(-\omega_n\) (to \(-\omega_n I\) on a joining collar) on the positive modes, \eqref{eq:5} is Fredholm of index zero.
Restriction to the core identifies the full solution space with the kernel of this form.
For the \(L^2\) extensions at infinity and fixed homogeneous conditions at finite ends, the energy derivative on the kernel, also after Schur reduction, is minus the full mass form.
\end{matching}

\begin{proof}
On the closed \(H^1\) subspace prescribed by the seams, even or odd reflection gives the trace bound with weights \(1+\omega_n\) in squared Fourier norm.
Adding the boundary sum with weights \(\omega_n\) to gradient energy plus mass therefore gives an equivalent Hilbert norm.
Bounded corrections are compact as forms by compact trace into \(L^2\), which gives index zero even under small complex perturbations of the principal coefficients.

For the traces just obtained, \(\sum_{n\ge1}(1+\omega_n)|h_n|^2<\infty\).
By \eqref{eq:4} and the estimates below, the positive-mode extensions therefore converge in energy.
We add the finitely many prescribed means separately.
On an infinite end a mean such as \(y^{1/2+ir}\) has only locally finite energy, but Green's formula on bounded strips already identifies the core kernel with the full solution space.

For the mass identity we restrict to \(L^2\) extensions at infinity.
For a mode normalized to one at \(Y\), differentiation of \eqref{eq:4} in energy and integration of the Wronskian give
\begin{equation}\label{eq:6}
              \partial_\lambda m_n=\int_Y^\infty V_0 u_n^2\,dy.
\end{equation}
The boundary term at infinity vanishes by exponential decay for a positive mode.
For an \(L^2\) mean \((y/Y)^\alpha\) it is proportional to \(y^{2\alpha-1}\), which tends to zero since \(\Re\alpha<1/2\).

On a finite interval with fixed homogeneous end condition we integrate over that interval with its weight \(V_\ell\).
Polarization gives the corresponding identity for fixed trace vectors on a joining collar.
The boundary term in \eqref{eq:5} therefore contributes minus the mass outside the core.
Both off-diagonal blocks in \eqref{eq:1} vanish at the kernel, so the Schur correction has zero first derivative there.
In particular the reduced derivative is nonsingular for a real self-adjoint eigenproblem.
\end{proof}

For bounded complex \(\lambda\) and sufficiently large \(Y\), the positive modes on a half collar satisfy
\begin{equation}\label{eq:7}
 m_n^\epsilon=m_n^0+
     O\big(\ell^2/\omega_n+\omega_n e^{-c\omega_n/\ell}\big),\qquad
 m_n^0=-\omega_n+O(1/\omega_n).
\end{equation}
Here \(0\) as a superscript on a positive mode denotes the ideal cusp.
For comparison, the free solution with value one at \(Y\) and the prescribed remote condition has modulus at most \(2e^{-\omega_n(y-Y)}\).
The hyperbolic sine and cosine formulas bound the inverse kernel for zero value at \(Y\) by \(C e^{-\omega_n|y-z|}/\omega_n\).

In the supremum norm weighted by \(e^{\omega_n(y-Y)/2}\) the resulting integral operator for the potential has norm \(O(|\lambda|/(\omega_n^2Y^2))\).
For large \(Y\) it is a contraction, giving exponential decay on both the finite and infinite strips.
Differentiation of the kernel costs an extra factor \(\omega_n\).

Finally, \(|V_\ell-y^{-2}|\le C\ell^2\) on the half collar.
In the integrated Wronskian of the two solutions this difference costs \(O(\ell^2/\omega_n)\), while the remote endpoint contributes the exponential error in \eqref{eq:7}.
Cauchy's formula gives the same estimates for fixed energy derivatives on smaller disks.

\subsection{Both mean channels on a joined collar}\label{sec:3.2}

A full collar of cuff length \(d\) has conformal length \(L=\pi/d-2Y\).
In the coordinate \(z=y-Y\) on \([0,L]\) its weight \(W(z)=V_d(Y+z)\) satisfies \(W\le C(Y+\min(z,L-z))^{-2}\).
At \(\lambda=0\) the mean interpolates its endpoint values affinely, so the map to the two inward derivatives is
\begin{equation}\label{eq:8}
       \frac{1}{L}\begin{pmatrix}-1&1\\1&-1\end{pmatrix}.
\end{equation}
For \(|\lambda|\le C_0d\) the correction to \eqref{eq:8} is \(\lambda(Y^{-1}I+o(1))\), uniformly as \(d\to0\).
Indeed the Dirichlet inverse of \(-\partial_z^2\) has kernel \(z_< (L-z_>)/L\le\min(z',L-z')\) in the integration variable \(z'\).
Its product with \(W\) has supremum operator norm \(O(1+|\log d|)\), so the normalized solutions differ from the affine ones by \(O(d(1+|\log d|))\) uniformly.

By \eqref{eq:6} the energy derivative of the map is the bilinear \(W\)-Gram matrix of the two solutions.
On bounded intervals at each end their values tend to the corresponding unit endpoint vector.
The remaining weight has uniformly small integral as those intervals grow, giving \(Y^{-1}I+o(1)\) for the derivative itself.

For positive modes symmetry about the middle of the collar gives the average of the two half-collar impedances (Neumann and Dirichlet) on the diagonal.
In aligned coordinates the off-diagonal entry is
\[
 c_n=1/f_n(L),\quad f_n(0)=0,\quad f_n'(0)=1,\quad
 f_n''=(\omega_n^2-\lambda W)f_n.
\]
For \(|\lambda|\le C_0d\), uniformly in \(n\ge1\),
\begin{equation}\label{eq:9}
 c_n=2\omega_n e^{-\omega_n L}
           \big(1+O(d/\omega_n)+O(e^{-2\omega_n L})\big).
\end{equation}
Variation of constants expresses \(f_n\) as \(\sinh(\omega_n z)/\omega_n\) minus the convolution of that kernel with \(\lambda W f_n\).
After multiplication by \(\omega_n e^{-\omega_n z}\) the difference from the free solution is \(O(d/\omega_n)\) since \(\int W=O(1)\).
Evaluation at \(L\) gives \eqref{eq:9}.

A twist by \(\tau\) turns multiplies the two transmission terms by \(e^{2\pi i n\tau}\) and its conjugate, with the fixed coordinate reversal included in the identification.
The mean map is unchanged.

\subsection{The graph at zero energy}\label{sec:3.3}

Burger \cite{Burger} relates the small eigenvalues of a degenerating compact hyperbolic surface to those of a weighted graph.
Here we derive the reduced form directly, since we also need its energy derivative and the traces on the ends left open.

Consider a fixed finite connected graph of ideal triangle pieces joined along opened half cuffs of length \(d/2\), with Neumann seams and any unused ends left ideal.
The same calculation applies to full pants joined along cuffs of length \(d\).
We denote the width of a cut by \(w\), so \(w=1/2\) for triangles and \(w=1\) for pants.
Each limiting piece has area \(2\pi w\).

At zero length and zero energy the nonnegative energy identity leaves only constants in the \(L^2\) kernel of each piece.
The mean line on an unused ideal cusp is spanned by \(y^{\alpha}\) with \(\alpha(1-\alpha)=\lambda,\ \alpha(0)=0\).
Its logarithmic derivative at \(Y\) is \(\lambda/Y+O(\lambda^2)\).

We reduce \eqref{eq:5} to the piece constants, using their actual values as coordinates.
The inverse on the complement of the limiting kernel stays bounded as \(d\to0\) by \eqref{eq:5} and \eqref{eq:7}--\eqref{eq:9}.
For \(|\lambda|\le C_0d\) both blocks coupling the constants to that complement are \(O(d)\).
Hence the Schur correction is \(O(d^2)\), and the reduced form is
\begin{equation}\label{eq:10}
 K_d(\lambda)=\frac{wd}{\pi}\mathcal L-2\pi w\,\lambda I+o(d),
\end{equation}
where \(\mathcal L\) is the ordinary graph Laplacian.
The edge differences in \eqref{eq:8} have weight \(w/L\), while each end adds \(w/Y\) to the core mass in the energy derivative.
The change in the core metric contributes \(O(d^2)\).
Omitting the off-diagonal mean entries would lose the graph interaction altogether, on a scale much larger than the transmission in \eqref{eq:9}.

The expansion with its uniform holomorphic error holds also for fixed twists.
Cauchy's estimate on smaller scaled disks gives \(K_d'=-2\pi w I+o(1)\).

On disjoint circles about the distinct eigenvalues of \(\mathcal L/(2\pi^2)\) in \(\lambda/d\), Rouch\'e's theorem gives the corresponding counts with multiplicity.
For small \(d\) these roots are eigenvalues, since the extended solutions are in \(L^2\), and their orders equal the dimensions of the eigenspaces by \eqref{eq:6} and \eqref{eq:1}.

For the ideal quadrilateral of \sect{2} the path has two vertices.
Its Laplacian has eigenvectors \((1,1)\) and \((1,-1)\) with eigenvalues \(0\) and \(2\), so \eqref{eq:10} gives levels \(0\) and \(d/\pi^2+o(d)\) on the quadrilateral.
At both levels the limiting constant on the first piece is nonzero.

On a path of any length the tridiagonal recursion determines an eigenvector from its first entry.
This entry cannot vanish, so every eigenspace is one-dimensional and the symmetric graph Laplacian has simple spectrum.
By \eqref{eq:10} the normalized vectors of piece constants converge up to sign to the corresponding graph eigenvectors.
The complementary part is \(O(d)\), so the trace at any unused ideal end of the first piece tends to a nonzero constant.
Since \(y^\alpha\) does not vanish at \(Y\), each of these levels has a nonzero mean there for small \(d\).

\section{Selection of the limiting polygon}\label{sec:4}

The path graph gives \(p\) simple low levels on \(P_0\) for small \(d\).
An ideal triangulation gives an upper bound of exactly \(p\), one negative direction per triangle for the energy form shifted by \(1/4\).
Equality will also allow us to exclude a resonance at the threshold.
By a \emph{threshold solution} we mean a solution at \(1/4\) with decaying positive modes and means \(C_i\sqrt y\) without logarithms, allowing all \(C_i\) to vanish.

\begin{selection}
For all sufficiently small \(d>0\), the spectrum of \(P_0\) below \(1/4\) consists in \(E\) of \(p\) simple levels, including zero, each with a nonzero mean at some external cusp.
In \(O\) it is empty.
Neither parity admits a nonzero threshold solution.
\end{selection}

\subsection{The spectrum and threshold of the ideal triangle}\label{sec:4.1}

The zero-mean restriction below is the polygonal analogue of the pseudo-Laplacian construction of Colin de Verdi\`ere \cite{CdV}.
Beyond fixed cuts on any ideal polygon, imposing zero means gives compact embedding of the form domain in \(L^2\).
Indeed, the transverse Poincar\'e inequality bounds the squared \(L^2\) norm above height \(H\) by \(C H^{-2}\) times the energy there, and the truncation is compact.
In particular the energies of \(L^2\) eigenfunctions with zero end means (cusp eigenfunctions) form a locally finite set with finite multiplicities.

For the unrestricted Neumann problem, cutting with Neumann data enlarges the form domain.
Only the means on the infinite ends lack compact embedding.
On each one the substitution \(u(y)=\sqrt y\,v(\log y)\) gives the half-line Schr\"odinger operator \(-\partial^2+1/4\) with a Robin endpoint, which has at most one eigenvalue strictly below \(1/4\).
Min--max on closed intervals below \(1/4\) gives discreteness there, with accumulation possible only at the threshold.

In \(O\) we can extend functions of zero boundary trace by zero to \(\mathbb H\).
For test functions we have
\[
 \int_{\mathbb H}|\nabla_{\mathrm{eucl}} u|^2\,dx\,dy
       -\tfrac14\int_{\mathbb H}|u|^2y^{-2}\,dx\,dy
 =\int_{\mathbb H}\big(|u_x|^2+|u_y-u/(2y)|^2\big)\,dx\,dy
\]
and the identity extends by density.
Equality in the lower bound forces the function to vanish, excluding all eigenvalues at or below \(1/4\).
This also disposes of threshold solutions in \(O\), since they are automatically in \(L^2\).

For an ideal triangle with Neumann sides we first exclude cusp eigenfunctions at or below threshold by a direct mass estimate.
In the triangle \(0,1,\infty\) the neighborhood \(y\ge1\) and its images under vertex permutations are three mutually tangent cusp neighborhoods.
On each strip of width one the zero mean bounds the mass by \(1/\pi^2\) times the energy.
The squared base trace is at most \(1/\pi\) times the energy by integrating the derivative of the transverse squared norm and using \(2ab\le a^2+b^2\).

The region left over consists up to null sets of vertical intervals ending at \(1\) with lower endpoints at least \(1/2\).
For \(0<x\le1/2\) the lower endpoint is the upper arc \((1+\sqrt{1-4x^2})/2\) of the left horoball, and the other half follows by reflection.
On each interval the fundamental theorem of calculus gives
\[
 |u(x,y)|^2\le 2|u(x,1)|^2+2(1-y)\int_y^1|u_y(x,v)|^2\,dv.
\]
The integrals of \(y^{-2}\) and \(2(1-y)y^{-2}\) from \(1/2\) to \(1\) are \(1\) and \(2(1-\log 2)<1\).
Thus the whole mass is at most the energy since \(2/\pi+1/\pi^2<1\).

The strip estimate used the vanishing of all three means.
To test the three means separately we need three Neumann solutions whose growing coefficients at the cusps are linearly independent.
They come from rescaling a single function, the classical modular Eisenstein series, defined for \(z=x+iy\) and real \(s>1\) by
\[
 \mathcal E(z,s)=\frac{1}{2\zeta(2s)}\sum_{(c,b)\in\mathbb Z^2\setminus\{(0,0)\}}
                     \frac{y^s}{|cz+b|^{2s}} .
\]
Its constant term is \(y^s+\xi(2s-1)y^{1-s}/\xi(2s)\), with
\(\xi(v)=\pi^{-v/2}\Gamma(v/2)\zeta(v)\).
The coefficient of \(e^{2\pi i n x}\) for \(n\ne0\) is
\[
 \frac{2}{\xi(2s)}\sqrt y\,|n|^{s-1/2}
          \left(\sum_{a\mid |n|}a^{1-2s}\right)
                    K_{s-1/2}(2\pi |n|y).
\]

These formulas follow by inserting the gamma integral and applying Poisson summation in \(b\) for \(c\ne0\).
The zero integral is \(\sqrt\pi\,\Gamma(s-1/2)|cy|^{1-2s}/\Gamma(s)\).
For the other terms we use
\[
 \int_0^\infty u^{v-1}e^{-Au-B/u}\,du=2(B/A)^{v/2}K_v(2\sqrt{AB})
\]
and group the summands by the product of \(c\) and the dual index.

Exponential convergence on compact sets continues the eigenfunction equation and symmetries.
The classical zeta functional equation and pole at one give opposite residues of \(\xi\) at zero and one.
Consequently the series is regular for \(1/2\le s<1\) and vanishes at \(1/2\).

The three functions \(\mathcal E(z/2,s),\mathcal E(z,s),\mathcal E(2z,s)\) are even on all sides.
For the vertical sides this follows from evenness and periodicity, while the reflection \(\bar z/(2\bar z-1)\) in the third side becomes an integer anti-M\"obius map of determinant \(-1\) under each scaling.
In cusp coordinates of period one on the double, the \(y^s\) coefficients at \(\infty,0,1\) are the rows of
\begin{equation}\label{eq:11}
 \begin{pmatrix}1&2^s&4^s\\4^s&2^s&1\\1&2^s&1\end{pmatrix}.
\end{equation}
These rows follow by substituting \(z=2w,-1/(2w),1-1/(2w)\), respectively, and applying integer modular transformations at the rational endpoints.
The matrix has determinant \(2^s(4^s-1)^2\).

For \(1/2<s<1\) a square-integrable eigenfunction of energy \(s(1-s)\) has only \(y^{1-s}\) in its means.
Green's identity with the three series at equal energy, on successively higher cuts, therefore forces all mean coefficients to vanish by \eqref{eq:11} and the nonzero Wronskian.

At \(s=1/2\) the series themselves vanish, but their derivatives in \(s\) solve the threshold equation.
The constant-term ratio \(-1\) makes the two differentiated powers contribute equal logarithmic terms, so the matrix of logarithmic coefficients is twice \eqref{eq:11} at \(s=1/2\).
Pairing with these derivatives forces every \(C_i\) of a threshold solution to vanish as well.
The cusp estimate now applies in both cases.
Only the constant remains below \(1/4\), so the Neumann form minus a quarter of the mass is nonnegative on the triangle's zero-integral subspace.

\subsection{Equality in the triangle bound excludes a threshold resonance}\label{sec:4.2}

\begin{proof}[Proof of the selection assertion]
The \(m-3\) diagonals of an ideal triangulation divide \(P_0\) into \(p=m-2\) ideal triangles.
By \sect{4.1} the hyperbolic form
\[
 Q(u)=\int|\nabla u|^2-\tfrac14\int|u|^2
\]
is nonnegative on the subspace cut out by the \(p\) triangle means.
On the other hand, the path in \eqref{eq:10} gives \(p\) distinct levels below \(1/4\), including zero, for every sufficiently small positive \(d\).
These exhaust the negative index of \(Q\) by min--max.
Each level has a nonzero external mean by \sect{3.3}, and we now fix any such \(d\).

Equality in this count also lets us remove the triangle means of a putative threshold solution.
Indeed, for real orthonormal eigenfunctions \(v_1,\ldots,v_p\) at the low levels \(\lambda_1,\ldots,\lambda_p\), the matrix of triangle integrals is invertible.
Otherwise some nonzero linear combination would have all triangle means zero yet strictly negative \(Q\).

For a threshold solution \(u\), a term \(C_i\sqrt y\) contributes constant mass per unit of \(\log y\).
We therefore cut off in this variable, writing \(u_R=\chi_R u\) with \(\chi_R\) smooth, equal to one up to \(R\), zero beyond \(2R\), and with derivative bounded by \(C/R\).
Testing the equation against \(\chi_R^2u\) leaves only the squared cutoff gradient in \(Q(u_R)\), giving \(O(1/R)\) since the mass on the transition region is \(O(R)\).

We also have \(Q(u_R,v_j)\to0\) for the polarized form.
Subtracting the weak equation tested on \(\chi_R v_j\) leaves only terms containing the cutoff gradient.
They are bounded by \(O(R^{-1/2})\|v_j\|_{H^1}\), since both mass and energy of \(u\) on the transition region are \(O(R)\).

The invertible matrix supplies coefficients \(c_R\) for which \(f_R=u_R-\sum_j c_{R,j}v_j\) has zero integral on each triangle.
The bounds
\[
 0\le Q(f_R)\le o(1)+o(1)|c_R|-\min_j(1/4-\lambda_j)|c_R|^2
\]
force \(c_R\to0\) and \(Q(f_R)\to0\).
Every triangle contribution is nonnegative, hence tends separately to zero.

On any one triangle, Cauchy--Schwarz on the mean-zero subspace gives \(Q_\triangle(f_R,\phi)\to0\) for a smooth test function compactly supported up to its sides.
Subtracting the mean of \(\phi\) has no effect because \(Q_\triangle(f_R,1)=0\).
On compact sets the cutoff is eventually one and \(c_R\to0\), so \(f_R\to u\) locally in \(H^1\).
Since the test functions need not extend across a diagonal, the limit satisfies the Neumann threshold equation even on the newly added sides.

Restriction to a vertical substrip and affine rescaling preserve the form of the cusp growth, a multiple of \(\sqrt y\) plus an exponentially small remainder.
The triangle result forces \(u=0\) on every piece.
\end{proof}

\section{A continued branch has a finite limit}\label{sec:5}

The choice of \(P_0\) will be useful only if the branch we follow has a finite limiting energy.
The usual bounds for a fixed ordered eigenvalue do not suffice, since a continued branch may cross arbitrarily many other levels.
Along a ray \(\ell_i=a_it\), \(1<a_i<2\), we use logarithmic time \(T=-\log t\) and reflect eigenfunctions to the smooth closed double.
The rays are analytic for \(t>0\), and the character spaces persist through crossings.

\begin{finitelimit}
Every analytic eigenvalue branch \(\lambda(T)\) continued in its original character space along such a ray has a finite limit as \(T\to\infty\).
\end{finitelimit}

\begin{proof}
The natural scale for possible escape is \(t^{-2}\), the scale of the angular energy at a shrinking cuff.
We first show that \(H=t^2(1+\lambda)\) has a limit, then rule out concentration at this scale.

For a real eigenfunction \(u\) normalized in mass, following the analytic branch through crossings, we differentiate the Rayleigh form in coordinates with fixed collar measure.
On a full shrinking collar the signed variable \(q=\ell\sinh r\) ranges over \([-c,c]\) for small fixed \(c>0\), with metric
\[
             f^{-2}dq^2+f^2 dx^2,\qquad f^2=\ell^2+q^2.
\]
At either end of the interval \(y=\ell^{-1}\arctan(\ell/c)\) is even analytic in \(\ell\), so the metric derivatives with respect to \(T\) on the remaining compact region are \(O(t^2)\) by \sect{2}.
Writing \(\Lambda=1+\lambda\), we obtain
\begin{equation}\label{eq:12}
 \lambda'=2\sum_{\mathrm{collars}}\int
  \frac{\ell^2}{f^2}\big(f^{-2}|u_x|^2-f^2|u_q|^2\big)\,dq\,dx
           +O(t^2\Lambda).
\end{equation}
The weighted angular term is at most \(\lambda\), so
\[
 (\log H)'=-2+\lambda'/\Lambda\le Ct^2,\qquad H=t^2\Lambda.
\]
Subtracting the integral of the upper bound makes \(\log H\) nonincreasing, so \(H\) has a finite, possibly zero, limit.

To pass from a limit for \(H\) to one for \(\lambda\), we need a sharper bound when \(H\) is small.
The circle Fourier inequality bounds the positive contribution in \eqref{eq:12} by \(Ct^2\|f^{-2}u_{xx}\|_2^2\).
The second derivative along a parallel circle differs from the tangential Hessian by a normal derivative times the geodesic curvature, of modulus at most one.
The integrated Bochner identity \(\|\nabla^2u\|_2^2=\lambda^2+\lambda\) thus gives \(\lambda'\le Ct^2\Lambda^2\).

If \(H\to0\), then \((\log H)'\le-2+CH\le-1\) eventually, making \(H\) integrable.
The bound \((\log\Lambda)'\le CH\) makes the function
\[
           \log\Lambda(T)-C\int_{T_0}^T H(v)\,dv
\]
nonincreasing and bounded below.
Adding back the convergent integral shows that \(\log\Lambda\), and hence \(\lambda\), has a finite limit.

If \(H\) has a positive limit, the upper bound for the angular contribution in \eqref{eq:12} must be asymptotically sharp along some sequence.
Indeed, if the weighted angular energy before its factor two stayed below \((1-\delta)\lambda\) for some \(\delta>0\), then \((\log H)'\) would eventually have a strictly negative constant upper bound.
Since \(\ell^2/f^2=\operatorname{sech}^2 r\), all but \(o(\lambda)\) of the energy is angular and concentrates in \(|r|<\eta\) for every fixed \(\eta>0\).

The mass concentrates there too, as follows by testing against \(u\) times a cutoff away from the smaller strip, at derivative cost \(O_\eta(\sqrt\lambda)\).
For fixed small \(\eta\) the modes of index greater than \(M\) have mass \(O(M^{-2})\) there because \(\ell^2\lambda=O(1)\).
Passing to a subsequence therefore gives a fixed real mode on one half collar with mass bounded below.

Writing \(w=\sqrt f\,u_n\) converts its mass to \(w^2\,dr\) and its equation to
\begin{equation}\label{eq:13}
\begin{gathered}
 w''+Qw=0,\qquad Q=R^2-B\operatorname{sech}^2 r,\qquad
 w(0)=0\ \text{or}\ w'(0)=0,\\
 R^2=\lambda-1/4,\qquad B=(2\pi n/\ell)^2+1/4 .
\end{gathered}
\end{equation}
Here \(f=\ell\cosh r\).
Testing \eqref{eq:13} against \(w\) times a fixed cutoff equal to one up to \(1/2\) and zero beyond one shows that \(B/R^2\to1\).
Indeed the radial energy bound and \(|f'/f|\le1\) give \(\int_0^1 w'^2\,dr=o(R^2)\).
The weighted and unweighted masses differ by \(o(1)\) and stay bounded below, while \(B/R^2\) is bounded.

In particular \(n\ne0\), and the half collar has length \(L=\operatorname{arsinh}(c/\ell)\asymp\log R\).
The estimate below contradicts concentration, since the mass in \([1,L]\) tends to zero while that in \([0,1]\) stays bounded below.
\end{proof}

\begin{massestimate}
For real solutions of \eqref{eq:13} with \(B/R^2\to1\), \(R\to\infty\) and \(L=\operatorname{arsinh}(c/\ell)\asymp\log R\), we have
\begin{equation}\label{eq:14}
                  \int_0^1 w^2\,dr\le C\int_1^L w^2\,dr.
\end{equation}
\end{massestimate}

\begin{proof}
The issue is how much mass can accumulate near the cuff, where \(Q\) may be small or negative.
The size of this region depends on \(D=|1-B/R^2|^{1/2}\).
We begin in the oscillatory region \(b\le r\le L\), where \(b=C_0\max(D,R^{-1/2})\) for a sufficiently large fixed \(C_0\).
On \([b,1]\) we have \(Q\asymp R^2r^2\), \(|Q'|\le CR^2r,\ |Q''|\le CR^2\), while on \([1,L]\) we have \(Q\asymp R^2\) with derivatives \(O(R^2e^{-2r})\).

The Liouville change \(d\xi=\sqrt Q\,dr,\ v=Q^{1/4}w\) gives
\[
 v_{\xi\xi}+(1+e)v=0,\qquad
 e=\frac{5(Q')^2}{16Q^3}-\frac{Q''}{4Q^2}.
\]
Since \(\int |e|\,d\xi=O(1/(Rb^2)+1/R)\) is bounded, differentiation of \(v^2+v_\xi^2\) bounds it above and below by constant multiples of some \(J>0\) for a nonzero solution.
The quantity \(|Q'|Q^{-3/2}\) is bounded as well, so \(E=w'^2+Qw^2\asymp J\sqrt Q\).

In particular \(w^2\le CJ/\sqrt Q\) on \([b,1]\), giving \(\int_b^1 w^2\le C(J/R)\log R\).
For a lower bound on \([1,L]\) we integrate \(2Qw^2=E-(ww')'\) and use \(|ww'|\le CJ\) at both endpoints.
Since \(E\asymp JR\) and \(Q\asymp R^2\) there, we obtain \(\int_1^L w^2\ge c_1 JL/R\).
As \(L\asymp\log R\), it remains to control the mass on the short interval \([0,b]\) by \(CJ/R\).

If \(D\le C_1R^{-1/2}\) for fixed large \(C_1\), both the range of \(\sqrt R\,r\) and the scaled coefficient \(Q/R\) are bounded.
At \(b\) we have \(w^2+w'^2/R=O(J/\sqrt R)\), so bounded evolution on that scale gives the desired integral bound.

For \(D>C_1R^{-1/2}\) with \(B<R^2\), monotonicity \(E'=Q'w^2\ge0\) and \(Q\ge R^2D^2\) bound the integral by \(bE(b)/(R^2D^2)=O(J/R)\).

When \(D>C_1R^{-1/2}\) and \(B>R^2\), the turning point is \(r_0=\operatorname{arsinh}D\asymp b\).
On \([r_0,b]\) the inequality \(E'\ge c_2 R^2 r_0 w^2\) and \(E(r_0)\ge0\) give the same bound, since \(E(b)=O(JRb)\).

In the forbidden region \([0,r_0]\) either initial condition permits a choice of sign with \(w,w'\ge0\) by convexity.
For \(h=(R^2r_0)^{-1/3}\) we have \(r_0>2h\) once \(C_1\) is large.
Up to \(r_0-h\) the equation gives \(w''\ge c_3 h^{-2} w\), so hyperbolic cosine comparison from each earlier point bounds the mass there by \(Ch w(r_0-h)^2\).

To relate this mass to the oscillatory region we need a derivative bound at the turning point, where \(E(r_0)=w'(r_0)^2\).
Comparison of Wronskians with \(\cosh(\sqrt{c_3}\,r/h)\) gives \(w'(r_0-h)\ge c_4 w(r_0-h)/h\), since \(r_0-h>h\).
Monotonicity of \(w'\) up to \(r_0\) then gives \(w(r_0)\le w(r_0-h)+h w'(r_0)\le Ch w'(r_0)\).
Combining the mass on the last interval of length \(h\) with the preceding comparison bounds the entire forbidden contribution by
\[
 Ch\,w(r_0)^2\le Ch^3 E(r_0)\le Ch^3 E(b)
       \le C\frac{JRb}{R^2r_0}=O(J/R).
\]
The bounds on both sides of \(b\) now give the mass comparison \eqref{eq:14}.
\end{proof}

\section{Mean phases and localization of a repeated root}\label{sec:6}

The behavior of the mean changes at \(1/4\).
Below this threshold the limiting eigenfunction has a nonzero mean, and the leading correction separates the two even signs at a positive limiting energy.
At the threshold the two powers describing the mean coalesce and a logarithmic solution replaces one of them.
Above it their relative phase winds indefinitely, and the choice of times at which to compare the two signs becomes part of the argument.

We write \(\lambda=s(1-s)\), with \(1/2<s<1\) for \(0<\lambda<1/4\) and \(s=1/2+ir\), \(r>0\), above threshold.
The Frobenius solutions \(F_s,F_{1-s}\) of \eqref{eq:4} have leading terms \(y^s,y^{1-s}\) at zero and Wronskian \(1-2s\).
Their regular singular series give analytic dependence on the squared length at bounded \(y\).
With the same Fourier normalization on all ends, the mean on end \(i\) is \(U_iF_s+I_iF_{1-s}\).
The short side imposes
\begin{equation}\label{eq:15}
 I_i=\rho_\epsilon(s)\ell_i^{1-2s}U_i,\qquad
 \rho_\epsilon(s)=-
 \frac{\Gamma(s+1/2)}{\Gamma(3/2-s)}
 \frac{\Gamma((1-s+b_\epsilon)/2)^2}
      {\Gamma((s+b_\epsilon)/2)^2},\qquad
 b_+=0,\quad b_-=1 .
\end{equation}
Indeed the solution
\(F_s=(\sin(\ell y)/\ell)^s
 {}_2F_1(s/2,s/2;s+1/2;\sin^2(\ell y))\)
satisfies \eqref{eq:4} at frequency zero.
In Gauss's connection formula at one, the Neumann condition cancels the coefficient of \(\cos(\ell y)\) at the short edge and the Dirichlet condition cancels the constant.
We give the calculation for all modes in \sect{7.2}.

The two ratios are distinct for \(1/2<s<1\) and for \(s=1/2+ir\), \(r>0\), since a nonzero solution cannot have both endpoint data zero.
On the latter line both ratios have modulus one.

\subsection{Limits strictly below threshold}\label{sec:6.1}

For \(\lambda\le1/4-\eta\), \(\eta>0\), the mass of normalized eigenfunctions stays tight on the limiting cores and their finite cusp extensions.
Indeed \eqref{eq:13} becomes \(w''=q(r)w\) with \(q\ge\eta\).
Either initial condition gives \(|w(r+h)|\ge\cosh(\sqrt\eta h)|w(r)|\) while both points are in the half collar.
Integrating after translation and summing modes bounds the mass more than distance \(h\) inward of the core cut by \(\cosh^{-2}(\sqrt\eta h)\).

Rellich compactness on compact subdomains and the weak equation now give, after passage to a common subsequence, orthonormal limits for any finite orthonormal family in one sector approaching the same energy.
By \sect{4} no such limit exists in \(O\), and the limiting space for each \(E\) sign has dimension at most one.
At zero the constant already occupies the \(E_+\) dimension.
Consequently at most one positive level, in \(E_-\), can approach zero, and zero itself is simple by connectedness.

For a positive limit \(\lambda_0=s_0(1-s_0)\) with \(1/2<s_0<1\), the two even signs may approach the same simple \(L^2\) level on \(P_0\).
We compare their scalar Schur complements in a basis normalized by full mass.
The reference mean line is spanned by \(F_{1-s}\), whereas the physical line is spanned by
\[
 F_{1-s}+\rho_\epsilon(s)^{-1}\ell_i^{2s-1}F_s .
\]
On a small fixed energy disk about \(\lambda_0\) with \(\Re s>1/2\), the form converges uniformly and the reference derivative is \(-1\) by \eqref{eq:6}.
On the real branch \eqref{eq:7} and the core estimate first give
\(|\lambda-\lambda_0|\le C(t^2+t^{2s-1})\).
In particular \(|s-s_0||\log t|\to0\), allowing us to replace \(t^{2s-1}\) by \(t^{2s_0-1}(1+o(1))\).

If \(u_{i0}\) denotes the normalized eigenfunction's mean coefficient at \(Y\), expansion by the Wronskian gives
\begin{equation}\label{eq:16}
 \lambda_\epsilon-\lambda_0
   =-(2s_0-1)\rho_\epsilon(s_0)^{-1} t^{2s_0-1}
            \sum_i a_i^{2s_0-1}\frac{u_{i0}^2}{Y^{2(1-s_0)}}
     +o(t^{2s_0-1}).
\end{equation}
The derivative of the impedance with respect to the added coefficient is \((2s_0-1)/Y^{2(1-s_0)}\), with the minus sign in \eqref{eq:16} coming from \eqref{eq:5}.
At least one mean is nonzero by \sect{4}, so the sum is strictly positive and the distinct ratios \(\rho_\epsilon(s_0)\) separate the two signs.

\subsection{The threshold}\label{sec:6.2}

The comparison in \eqref{eq:16} degenerates as the two exponents coalesce.
For \(s=1/2+ir\) we retain the logarithmic solution at \(r=0\) by writing the mean on end \(i\) as \(A_i C+D_i D_*\) in the regular basis
\[
 C=(F_s+F_{1-s})/2,\qquad D_*=(F_s-F_{1-s})/(2ir).
\]
The divided difference of the regular singular series is analytic at \(r=0\), and the Wronskian of this basis is one.
At \(r=\ell=0\) the mean on the \(i\)-th end becomes \(A_i\sqrt y+D_i\sqrt y\log y\).

By \sect{4} and \eqref{eq:5}, the threshold problem on the core with \(D=0\) is invertible.
To prescribe \(D\) we use the Robin operator for \(C\) with source \(D/C(Y)\) in the flux equation.
Solving for the remaining coefficients gives, for small \(r,t\),
\[
             A=L(t,r,\epsilon)D,\qquad L(t,r,\epsilon)\to L_0 .
\]
The two signs have the same limit by \eqref{eq:7} and core convergence, and Green's identity with the unit Wronskian makes \(L_0\) real symmetric.
In the odd sectors there is no mean to prescribe and the whole problem remains invertible.

Since \(\rho_\epsilon(1/2)=-1\) and the ratios invert under \(r\mapsto-r\), we can write \(\rho_\epsilon(1/2+ir)=-\exp(2ir h_\epsilon(r))\) with \(h_\epsilon\) real even analytic at zero.
Logarithmic differentiation in \eqref{eq:15} and gamma reflection give \(h_+(0)-h_-(0)=\psi(3/4)-\psi(1/4)=\pi\).
In terms of \(A=U+I,\ D=ir(U-I)\) the physical equations become
\begin{equation}\label{eq:17}
 \cos(r b_i) A_i+\frac{\sin(r b_i)}{r}D_i=0,\qquad
 b_i=T-\log a_i+h_\epsilon(r).
\end{equation}
The regular basis extends these equations to \(r=0\), where the matrix acting on \(D\) is \(T I+O(1)\), hence invertible for large \(T\).
For \(r=iu\to0\) nonzero, division by the hyperbolic cosine gives diagonal terms \(\tanh(u b_i)/u\) comparable to \(\min(T,1/|u|)\).
They tend uniformly to positive infinity and hence dominate the bounded matrix \(L\).

For real nonzero \(r\to0\), a solution normalized by \(\|D\|=1\) must satisfy \(|\sin(rT)|=O(|r|)\) by \eqref{eq:17}, since \(L\) and \(b_i-T\) stay bounded.
We can therefore divide by \(\cos(rT)\), obtaining the two matrices
\[
 \frac{\tan(rT)}{r}I+L_0-\operatorname{diag}(\log a_i)
                                      +h_\epsilon(0)I+o(1).
\]
The fixed parts of these matrices differ by the scalar shift \(\pi\).
On the full positive orthant we can separate the values of \(-\log a_i\) by more than \(2\|L_0\|+\pi\).
The gaps of \(L_0-\operatorname{diag}(\log a_i)\) then exceed \(\pi\), so the two shifted spectra are simple and disjoint.
Their joint discriminant is real analytic on the orthant and hence cannot vanish identically on the smaller box \((1,2)^m\).

Outside this zero set the limiting direct sum has at most a one-dimensional kernel for any scalar shift.
Indeed, from a sequence of kernels of dimension at least two in the direct sum we could extract a subsequence along which the scalar term and two orthonormal kernel vectors converge.
The limiting vectors would contradict joint simplicity.

\subsection{A sequence selected by the actual phase}\label{sec:6.3}

Above threshold the mean on a long collar can be close to a standing wave at the limiting energy.
To find times at which the complementary problem stays invertible we first determine which values of the mean phases to avoid.

For a candidate limit \(\lambda_0=1/4+r_0^2\), \(r_0>0\), we take the analytic square root \(r=\sqrt{\lambda-1/4}\) near \(r_0\) and \(s=1/2+ir\).
We first regard the phase parameters \(z_i\) on \(P_0\) as independent, imposing
\begin{equation}\label{eq:18}
 I_i=B_i U_i,\qquad B_i=\rho_\epsilon(s)z_i .
\end{equation}
At \(z=0,\lambda=\lambda_0\), the imaginary part of the boundary pairing with the conjugate solution gives the flux identity \(r_0\sum_i|U_i|^2=0\).
The kernel is therefore precisely the even cusp space \(V_E\) of \sect{4.1}.
In \(O\) we have the odd cusp space \(V_O\).
Since all their means vanish, these spaces remain in their respective kernels at \(\lambda_0\) for arbitrary \(z\).

We use fixed complements and real bases of the cusp spaces orthonormal on the whole limiting polygon.
At \(z=0\) the complementary blocks are invertible, and by \eqref{eq:5} varying \(z\) adds a finite-rank form rational in \(z\).
Finite matrix inversion thus gives rational complementary inverses away from the zeros of a polynomial nonzero at the origin.
We include the trace denominators among its factors and call \(z\) \emph{regular} when it avoids these zeros for both signs.

At zero length and regular \(z\) the cusp reductions satisfy
\begin{equation}\label{eq:19}
     K(\lambda_0)=0,\qquad \partial_\lambda K(\lambda_0)=-I.
\end{equation}
This holds even for energy-dependent \(B_i\) through the specified values.
Indeed, the derivative of a mean impedance in \eqref{eq:5} is multiplied by two zero traces on the kernel, while \eqref{eq:6} accounts for all the remaining mass.
An empty block has determinant one.

\begin{localization}
Suppose a continued branch tends to \(\lambda_0>1/4\), and let \(r(T)=\sqrt{\lambda(T)-1/4}\) for large \(T\).
Then \(\lambda_0\) belongs to the cusp spectrum of its parity.
For every prescribed point \(\tau\) on the unit circle there are arbitrarily late times \(T\) at which
\begin{equation}\label{eq:20}
                        e^{2ir(T)T}=\tau .
\end{equation}
If the vector \(z=(\tau a_i^{-2ir_0})_i\) is regular, then along any such sequence of times tending to infinity
\begin{equation}\label{eq:21}
             |\lambda(T)-\lambda_0|=O(t^2),\qquad
               e^{2ir_0T}=\tau+O(Tt^2).
\end{equation}
\end{localization}

\begin{proof}
The actual phase \(2r(T)T\) tends continuously to \(+\infty\), so the intermediate value theorem applies to every sufficiently large lift of the argument of \(\tau\).
Only finitely many choices of \(\tau\) can be nonregular for fixed \(a\), since the exceptional polynomial is nonzero at zero.
In an odd sector there is no restriction on \(\tau\).

Along a regular choice the physical multipliers at \(\lambda(T)\) converge to those of \eqref{eq:18} at \(z_i=\tau a_i^{-2ir_0}\).
The physical complementary inverses are therefore bounded.
If the relevant cusp space were empty the matching problem would be invertible, contradicting the branch.
This already restricts the possible limits to the countable union of the two cusp spectra.

To estimate \(\delta=\lambda(T)-\lambda_0\) we freeze each multiplier \(B_i\) at its value at the sampled time and energy.
At zero length the reduced matrix at \(\lambda(T)\) is then \(-\delta I+O(|\delta|^2)\) by \eqref{eq:19}, uniformly for these multipliers near their regular limit.

Restoring the lengths \(\ell_i=a_it\) at this same energy changes the interior part of \eqref{eq:5} by \(O(t^2)\), since the core metric is analytic in the squared lengths by \sect{2}.
For the positive modes, \eqref{eq:7} gives the same bound on the impedance increments.
For the means, the Frobenius series of \sect{6} show that the basis functions and their derivatives at \(Y\) are analytic in \(\ell_i^2\).
With the multipliers fixed and the trace denominators bounded away from zero, the mean impedances therefore change by \(O(t^2)\) as well.

The complementary inverse stays bounded, so the \(O(t^2)\) estimate passes through the Schur reduction.
Applying the physical reduced matrix to a unit kernel vector gives
\[
 |\delta|\le C\bigl(|\delta|^2+t^2\bigr).
\]
Since \(\delta\to0\), we can absorb the quadratic term on the left to obtain \(\delta=O(t^2)\).
Dividing by \(r(T)+r_0\) gives \(r(T)-r_0=O(t^2)\), so replacing \(r(T)\) by \(r_0\) in the exponential of \eqref{eq:20} costs \(O(Tt^2)\).
\end{proof}

Had we fixed \(2r_0T\) at the outset, we would have needed a prior bound on \(T(r(T)-r_0)\).
The inverse bound above concerns the compact matching form along the selected sequence, with the entire cusp space retained.
We need no uniform estimate on the closed-surface reduced resolvent throughout the degeneration.

With \(d\) fixed, each of the countably many cusp energies \(\lambda_0\) determines an admissible domain \(\Omega\) and cut height \(Y\) as in \sect{2}.
In \sect{9} we exclude exceptional directions for all these energies at once, obtaining a single \(a\) for which \(\tau=1\) works in every test.
Only the sampling times in \eqref{eq:20} depend on a hypothetical branch.

\section{Independent variations of the nonconstant modes}\label{sec:7}

At a cusp eigenvalue with regular phase parameters the means vanish on the entire limiting kernel.
The nonconstant modes detect its vectors, but changing the length of one collar changes all its impedances at once.
To separate their effects we exploit a feature of reflection at the far end of the collar.
Its contribution is invisible in the power series in length, yet its exponential rate distinguishes the frequencies.

We construct two holomorphic solutions with the same expansion in length.
A factorial remainder estimate on sectors wider than a half plane makes a formal identity hold for each solution separately.
Comparing their exact boundary data then allows us to vary finitely many impedances independently \emph{in the identity}, even along a single geometric ray \(\ell_i=a_it\) with rationally independent \(1/a_i\).

Around \(\lambda_0>1/4\) we take concentric closed energy disks \(D_{\rm in}\subset\operatorname{int}D_{\rm out}\) small enough that \(s(\lambda)\) from \sect{6.3} stays in \(\Omega\).
For the corrections \(m_n+\omega_n\) the norm is the supremum of the disk algebra norms on \(D_{\rm out}\) over all positive modes and ends.
On the integration circle \(\partial D_{\rm in}\) this same norm controls energy derivatives by Cauchy's estimate.

\subsection{Two sectorial solutions and uniqueness}\label{sec:7.1}

The poles of \(V_\ell\) prevent us from imposing decay along the positive real axis when \(\ell>0\).
Decay along rays passing above or below the poles of \eqref{eq:4} defines the upper and lower impedances \(m_n^\uparrow,m_n^\downarrow\).
As functions of small complex \(\ell\) they are holomorphic respectively in
\[
 -\delta<\arg\ell<\pi+\delta,\qquad -\pi-\delta<\arg\ell<\delta
\]
for some \(\delta>0\).
Their corrections have the same asymptotic expansion, with constant term \(m_n^0+\omega_n\).
On slightly smaller closed sectors still wider than a half plane the error before degree \(N\) is at most \(C A^N N!|\ell|^N\) in the stated norm.

For the upper solution we seek decay along a ray \(y=Y+e^{i\phi}v\), \(v\ge0\), such that \(\cos\phi>c>0\) and \(\sin(\arg\ell+\phi)>c\).
The first inequality ensures decay for the free equation and the second keeps the ray away from the poles.
For \(\delta=\pi/10\) we may locally fix \(\phi\) close to \((\pi/2-\arg\ell)/2\).

Along the ray we have \(|V_\ell(y)|\le C/(Y+v)^2\), by smallness of \(|\ell|Y\) for \(v\le C_1Y\) and by
\[
 |\sin(\ell y)|\ge|\sinh(\Im(\ell y))|,\qquad \Im(\ell y)\ge c|\ell|v/2
\]
for larger \(v\).
Writing the logarithmic derivative as \(-\omega+h\), \(\omega=\omega_n\), we obtain the integral equation
\begin{equation}\label{eq:22}
 h(y)=\int_y^\infty e^{-2\omega(z-y)}
                  \big(\lambda V_\ell(z)+h(z)^2\big)\,dz.
\end{equation}
The exponential kernel has norm at most \(1/(2c\omega)\), so for large \(Y\) the map contracts a ball of radius \(C/(\omega Y^2)\).
Exponentiating an integral of the logarithmic derivative gives a nonvanishing decaying solution.

Where two choices of ray overlap we can deform the integral iterates in the wedge between them.
The estimates hold for parallel tails throughout the wedge, since positive combinations of the admissible directions retain both strict bounds.
The far connecting arcs contribute exponentially little.
Cauchy's theorem and uniform convergence thus give the same holomorphic value at the base.
Reversing the sign of the imaginary-part condition gives the lower solution.

To obtain a remainder uniform in the mode, we expand the quadratic recursion \eqref{eq:22} in ordered full binary trees.
A tree with \(b\) leaves has \(2b-1\) vertices, each contributing
\(e^{-2\omega e^{i\phi}v_j}e^{i\phi}\,dv_j\)
for a nonnegative increment \(v_j\).
Each leaf contributes in addition \(\lambda V_\ell(Y+e^{i\phi}\sum_{\mathrm{path}}v_j)\), with the sum taken along its path from the root.

For \(S=\sum v_j\) the product of leaf factors is bounded by \((C/Y^2)^b\) on the ray of integration.
The small argument bound gives the same estimate in the complex length disk \(|\ell|\le c_0/(Y+S)\).
The remainder before degree \(N\) is therefore bounded by
\[
             (C/Y^2)^b\,[C'(Y+S)|\ell|]^N .
\]
Inside the disk of half that radius this is Taylor's estimate.
Outside it we bound the first \(N\) coefficients by Cauchy's formula, absorbing the finite geometric sum into \(C'^N\).

The factorial comes from the moments of the exponential kernel.
We split \(e^{-2c\omega S}\) into two equal factors, one of which absorbs \((Y+S)^N\) at a cost of \(C_Y A^N N!\).
Integration against the other contributes at most \((C''/\omega)^{2b-1}\), so the sum over at most \(4^b\) trees for each \(b\) converges for large \(Y\).

In each Taylor coefficient we can rotate the increments to the positive real direction, since the expanded factors have possible singularities only at \(y=0\).
Thus both sectors give the same expansion with the cusp value at zero.
Uniformity on a slightly larger energy disk gives holomorphy in the stated Banach norm.

The discriminant will be a holomorphic function of these data.
More generally the factorial estimate survives composition with a holomorphic scalar or Banach-valued germ at the limiting data, including analytic dependence on \(t\) itself.
Successive limits in the remainder estimates bound the input coefficients by \(CA^j j!\).
On disks of radius \(c/N\) the truncated input then lies in a fixed smaller ball about its limit for sufficiently small \(c\).

On the sector inside this disk a bounded derivative controls the difference between the composition and its value on the truncation.
For the latter, Taylor's estimate on the half disk and \((CN)^N\le(Ce)^N N!\) give the required bound.
Taking \(N=j+1\) also bounds the resulting coefficients.
Outside the half disk the coefficient bounds and \(j! N^{N-j}\le e^N N!\) for \(j<N\) suffice after increasing the exponential constant.

\begin{uniqueness}
Suppose a scalar holomorphic function on a sector at zero satisfies
\(\lvert f(t)\rvert\le CA^N N!\lvert t\rvert^N\) for every \(N\), uniformly on a closed subsector of opening greater than \(\pi\).
Then \(f\) vanishes identically.
\end{uniqueness}

\begin{proof}
Taking \(N\) proportional to \(1/|t|\) with a sufficiently small constant gives \(O(e^{-c/|t|})\).
The opening allows us, after rotation and inversion, to work on a full right half plane \(\Re z>B\), where the resulting holomorphic function \(g(z)\) is bounded by \(Ce^{-c|z|}\).

For small real \(w\), the integral of \(g(z)e^{wz}\) on a vertical line vanishes by shifting the line to the right.
It is holomorphic for \(|\Im w|<c/2\), hence vanishes for all real \(w\).
Fourier uniqueness on that line gives \(g=0\) and the identity theorem gives the assertion.
\end{proof}

\subsection{The exact transformations}\label{sec:7.2}

The physical solution and the two decaying solutions determine three lines of Cauchy data.
In the Frobenius basis the passage from one line to another amounts to multiplying a single ratio.
For \(\omega=\omega_n>0\) let \(D\) denote the ratio in \(F_s+D F_{1-s}\).
Conjugating multiplication of \(D\) by \(R\) with the fundamental matrix induces a fractional linear transformation \(\mathcal T_n(R)\) of the impedance at \(Y\).
Identifying \(+,-\) with \(+1,-1\), we write
\begin{equation}\label{eq:23}
 P=e^{i\pi s},\quad q=e^{-2\pi^2/\ell},\quad
 R_\epsilon(v)=\frac{1-\epsilon P^{-1}v}{1+\epsilon Pv},\qquad
 J(v)=\frac{1-P^{-2}v}{1-P^2v}.
\end{equation}
On the positive length ray the physical impedance and the lower continuation are given by
\begin{equation}\label{eq:24}
 m_n^\epsilon=\mathcal T_n(R_\epsilon(q^n))m_n^\uparrow,\qquad
 m_n^\downarrow=\mathcal T_n(J(q^{2n}))m_n^\uparrow .
\end{equation}
Here \(q^n=\exp(-\pi\omega_n/\ell)\).

For the physical solution the relevant connection coefficients are those at the short side.
With \(\kappa=i\omega/\ell\), substitution in \eqref{eq:4} gives
\[
 F_s=(\sin(\ell y)/\ell)^s
 {}_2F_1((s+\kappa)/2,(s-\kappa)/2;s+1/2;\sin^2(\ell y)).
\]
For hypergeometric parameters \(a,b,c\) with \(c-a-b=1/2\), the regular term and the square-root term at \(z=1\) have leading coefficients
\(\Gamma(c)\Gamma(1/2)/(\Gamma(c-a)\Gamma(c-b))\) and
\(\Gamma(c)\Gamma(-1/2)/(\Gamma(a)\Gamma(b))\).
These follow from the beta integral and the differentiated series.

The cancellations in \sect{6} therefore give the physical ratio
\begin{equation}\label{eq:25}
 D^\epsilon=-\ell^{1-2s}\frac{\Gamma(s+1/2)}{\Gamma(3/2-s)}
       \prod_{\pm}\frac{\Gamma((1-s+b_\epsilon\pm\kappa)/2)}
                         {\Gamma((s+b_\epsilon\pm\kappa)/2)}.
\end{equation}
This includes \eqref{eq:15} for frequency zero.

For the two decaying solutions we need the connection at infinity.
The coefficient of \((-z)^{-b}\) is \(\Gamma(c)\Gamma(a-b)/(\Gamma(a)\Gamma(c-b))\), from the beta integral first for \(\Re a>\Re b>0,\ \Re c>\Re b\) on the negative axis, then by continuation.
Interchanging \(a,b\) gives the other coefficient.

On the upper imaginary \(y\) axis the prefactor has phase \(e^{i\pi s/2}\).
The exponent \(-(s-\kappa)/2\) produces the \(e^{+\omega y}\) solution upon continuation into the upper right quadrant.
Indeed the Frobenius expansions at \(e^{2i\ell y}=0\) give the two solutions \(e^{\pm\omega y}(1+O(e^{2i\ell y}))\) with exponents differing by a nonreal number.
Cancellation of the growing term in that quadrant and gamma duplication give
\[
 D^\uparrow=-\ell^{1-2s}\frac{\Gamma(s+1/2)}{\Gamma(3/2-s)}
  e^{i\pi(s-1/2)}2^{2s-1}\frac{\Gamma(1-s+\kappa)}{\Gamma(s+\kappa)} .
\]

For positive \(\ell\) all finite poles lie on the real axis.
Hence the short path from a small positive point to the upper imaginary axis and the ray from \(Y\) into the upper right quadrant can be joined in the upper half plane.
At large imaginary part the series in \(e^{2i\ell y}\) converge along the whole connecting horizontal segment.
The cancellation therefore selects precisely the decaying line of \eqref{eq:22}.

In the lower half plane the same calculation reverses the phase and replaces \(\kappa\) by \(-\kappa\), giving \(D^\downarrow\).
Gamma reflection in the negative-\(\kappa\) factor of \eqref{eq:25} produces
\(\sin(\pi(s+b_\epsilon-\kappa)/2)/\sin(\pi(1-s+b_\epsilon-\kappa)/2)\).
With \(v=e^{i\pi\kappa}=q^n\), division by \(e^{i\pi(s-1/2)}\) and expansion of the sines in exponentials give
\[
 \frac{D^\epsilon}{D^\uparrow}=
 \frac{1-\epsilon P^{-1}v}{1+\epsilon Pv},\qquad
 \frac{D^\epsilon}{D^\downarrow}=
 \frac{1-\epsilon Pv}{1+\epsilon P^{-1}v}.
\]
The first expression is \(R_\epsilon(q^n)\) and their quotient is \(J(q^{2n})\), giving \eqref{eq:24}.

Stirling's formula at fixed \(n\) yields the limiting upper ratio
\begin{equation}\label{eq:26}
 D_n^0=-\frac{\Gamma(s+1/2)}{\Gamma(3/2-s)}
                                    (\omega_n/2)^{1-2s}\ne0.
\end{equation}

For a fixed mode the derivative of its impedance under \(D\mapsto e^\eta D\) at zero parameter is \((1-2s)D/(F_s(Y)+D F_{1-s}(Y))^2\).
It is nonzero at \eqref{eq:26} since the decaying solution does not vanish at a sufficiently high cut.

The calculation for a fixed mode leaves a uniformity question, since conversion from Frobenius data to traces at \(Y\) can amplify errors exponentially in \(n\).
With \(q\) or \(v=q^2\) treated as an independent small argument, the maps in \eqref{eq:24} are jointly holomorphic near \(t=0\) in that argument, \(t\), and the bounded input corrections.

In fact the fundamental matrix at \(Y\) and its inverse have norms at most \(e^{Cn}\) uniformly even for small complex \(t\).
On \(0<y\le1/\omega_n\) the change of variable \(y\mapsto\omega_n y\) gives a convergent Frobenius solution at scaled position one with length parameter \(\ell/\omega_n\) and at most polynomial prefactors.
From there to \(Y\) the system for \((u,u'/\omega_n)\) has norm \(O(\omega_n)\), and the Wronskian is fixed.

The conjugated change of data is consequently \(I+O(e^{C'n}|q|^n)\) or \(I+O(e^{C'n}|v|^n)\), with polynomial factors from \((1,m_n)\) absorbed into the exponent.
For sufficiently small arguments the first coordinate stays bounded away from zero and all corrections converge uniformly.
The powers indexed by \(n\) compensate for the growth of the fundamental matrices, so we never need arbitrary bounded changes of infinitely many Frobenius ratios.

\subsection{Independent finite changes in an identity}\label{sec:7.3}

Two frequencies on different ends could in principle give the same exponential rate, making their contributions indistinguishable.
Here we assume \(1/a_1,\ldots,1/a_m\) rationally independent to separate the rates across ends.
Within one end the higher powers of a single mode still mix with the other frequencies.
We denote the common formal expansion of the upper and lower corrections on all ends by \(M(t)\), with constant term \(M^0\).
The jump \(\mathcal J(\mathbf v)\) multiplies the ratio on end \(i\) in mode \(n\) by \(J(v_i^n)\) and converts the result back to a correction at the cut.

The finite flows in the next statement are obtained by exponentiating a finite linear combination of the Taylor coefficients of \(\log J(v^n)\) on each end.
Only finitely many modes enter each such combination.

\begin{identitylemma}
If a holomorphic scalar germ \(F(t,M)\) about \((0,M^0)\) satisfies \(F(t,M(t))=0\) formally, the identity persists after any finite sequence of \(\mathcal J(\mathbf v)\) with independent auxiliary arguments, coefficient by coefficient.
In particular at \(t=0\) it persists under the finite flows below.
If a germ \(F(t,M,\mathbf q)\) vanishes on the upper solution with \(q_i(t)=e^{-2\pi^2/(a_it)}\) for all small positive \(t\), each Taylor coefficient in independent \(\mathbf q\) has the same formal vanishing property.
\end{identitylemma}

\begin{proof}
Sectorial uniqueness in \sect{7.1} makes both evaluations of the first germ vanish separately.
If \(c_k(t)\) are the Taylor coefficients of \(F(t,\mathcal J(\mathbf v)M^\uparrow(t))\) in the auxiliary variables, then substituting \(v_i=q_i(t)^2\) recovers the lower evaluation by \eqref{eq:24}.
We obtain
\[
 \sum_k c_k(t)e^{-A_k/t}=0,\qquad A_k=4\pi^2\sum_i k_i/a_i.
\]
For nonnegative integer multi-indices the weights are locally finite and distinct by rational independence.

We argue in increasing order of weight, assuming that the earlier coefficients vanish identically.
After division by \(e^{-A_k/t}\) the tail is exponentially small on the positive ray.
More precisely, if \(\Delta_k\) is the gap to the next weight, then
\[
  |c_k(t)|\le C e^{-\Delta_k/(2t)}
      \sum_{A_l>A_k}\rho^{-|l|} e^{-(A_l-A_k)/(2t_0)}
 \qquad(0<t\le t_0),
\]
by Cauchy's bounds on an auxiliary polydisk of radius \(\rho\), with \(t_0\) small.
The expansion of \(c_k\) must therefore vanish, so sectorial uniqueness makes \(c_k\) identically zero on the upper sector.
This justifies the induction without any uniform lower bound on the gaps.

Before evaluation on \(M^\uparrow\), each coefficient is again a holomorphic germ, allowing any finite number of iterations.
For the assertion with \(\mathbf q\) the same induction starts with half the weights.

To pass from repeated jumps to continuous variations we exploit polynomial dependence on the number of repetitions.
The auxiliary arguments at different ends are independent, so we can work on one end.
Since the multipliers commute, repeating a jump an integer number of times raises its multiplier to that power.
In fixed total auxiliary degree \(l\) only modes \(n\le l\) enter, and the coefficient is polynomial in the repetition counts by expansion of the logarithm at one.
Vanishing on the nonnegative integer grid allows us to replace those counts by small complex powers, without a common domain for arbitrarily many repetitions.

A root-of-unity average now singles out a prescribed degree \(k\).
For the \(k\) arguments \(v e^{2\pi i j/k}\), \(0\le j<k\), each with power \(b/k\), the logarithm of the product first has a possible term in degree \(k\), with coefficient \(bL_{kn}\), where
\begin{equation}\label{eq:27}
 L_{kn}=[v^k]\log J(v^n)=
 \begin{cases}
 (P^{2l}-P^{-2l})/l,& k=l n,\quad l\ge1,\\
 0,& n\nmid k.
 \end{cases}
\end{equation}
In the coefficient of \(b^j v^{kj}\) each of the \(j\) logarithm factors must contribute its first possible degree.
We thus recover exactly the order \(j\) coefficient of the exponential flow generated by \(L_{kn}\).
Separate variables for different \(k\) give all mixed coefficients.
By holomorphy the identity holds at \(t=0\) after the changes
\begin{equation}\label{eq:28}
 D_n^0\longmapsto D_n^0\exp\left(\sum_{k=1}^N u_k L_{kn}\right)
\end{equation}
for small \(u\), leaving all modes above \(N\) unchanged.
\end{proof}

The first two modes show how these flows undo the mixing at one end.
Writing \(A=P^2-P^{-2}\) and \(B=(P^4-P^{-4})/2\), the logarithmic changes in \eqref{eq:28} are
\[
 \binom{\delta\log D_1}{\delta\log D_2}
    =\begin{pmatrix}A&B\\0&A\end{pmatrix}\binom{u_1}{u_2}.
\]
At a fixed energy the second flow affects both modes, but \(u_1=-Bu_2/A\) cancels its effect on the first.
The same triangular elimination works for any finite list.

For every \(N\) the diagonal in \eqref{eq:27} is \(2i\sin(2\pi s)\ne0\) near \(s_0=1/2+ir_0\).
Together with the nonzero impedance derivative at \eqref{eq:26}, this makes the map
\begin{equation}\label{eq:29}
       (\lambda,u)\longmapsto(\lambda,d_1,\ldots,d_N),\qquad
              d_n=m_n^{\rm changed}-m_n^0
\end{equation}
a local biholomorphism at \((\lambda_0,0)\), common to all four problems.
Here \(d_n\) denotes an impedance increment on one end, with the internal length \(d\) fixed throughout.
The entries of the triangular matrix depend on energy, so prescribing the \(u_k\) does not prescribe constant increments as the roots move.
We therefore study the multiplicity of factors in the joint variables \((\lambda,d_1,\ldots,d_N)\).

\section{Separating a whole cusp cluster}\label{sec:8}

{\interlinepenalty=10000
At a cusp eigenvalue \(\lambda_0>1/4\) of either parity, the variations in \eqref{eq:29} allow us to compare two sectors one mode at a time.
We group \(E_+,E_-\) with \emph{one} odd sign, writing \(A_\nu\) for the ideal form \eqref{eq:5} in each of these three sectors with mean data \eqref{eq:18} when present.
An impedance increment \(d_n\) in a positive mode with trace \(h_n\) adds the rank-one form \(-d_n h_n^t h_n\).
At a regular energy the relative determinant is \(1-d_n h_n A_\nu^{-1}h_n^t\).
For a list of \(N\) traces detecting the entire cusp space, we seek a single \(z\) for which the coefficients of \(d_n\) differ as meromorphic germs in energy,
\[
             h_n A_\nu^{-1}h_n^t\not\equiv h_n A_\eta^{-1}h_n^t
                \qquad(\nu\ne\eta,\ 1\le n\le N).
\]
\par}

The reason for this test is that, up to units, the reduced determinants are affine in each increment separately.
Once the traces detect the whole kernel, this rules out a repeated factor within one determinant.
A factor shared by two determinants would force equality of the two Green entries for at least one mode on the list.
The factors here are taken in the joint variables of \eqref{eq:29}, so the test allows the increments to vary with energy.

With either choice of the odd sign, each comparison involves a mean in at least one sector.
The pair \(O_+,O_-\) has identical ideal forms and will require the exponentially small reflections of \sect{7.2}.

To count all the roots near \(\lambda_0\), we introduce an auxiliary problem at lengths \(\ell_i=a_it\) prescribing \(m_{in}=-\omega_n+M_{in}\) in the positive modes and the mean line \(F_s+\rho_\epsilon(s)z_iF_{1-s}\), where the variables \(M\) (common across the nonconstant impedances) and \(z\) (near zero) are treated as independent; the geometric boundary conditions are restored in \sect{9}.
In each sector we reduce \eqref{eq:5} by \eqref{eq:1} to the fixed cusp space.
At the reference data the product of the three determinants has an isolated zero of order
\[
                         B_*=2\dim V_E+\dim V_O
\]
by \eqref{eq:19}, with empty blocks contributing one.

The disks of \sect{7} can be taken small enough that the complementary blocks are invertible on \(D_{\rm out}\) and the reference product has no other zero there.
By compactness, invertibility on \(D_{\rm out}\) and nonvanishing of the product on \(\partial D_{\rm in}\) persist in one product neighborhood of \((t,M,z)=(0,M^0,0)\).

Integration of \(\lambda^j\,d\log\det/(2\pi i)\) for the product on the inner circle gives holomorphic power sums.
Newton's identities yield the monic polynomial of the \(B_*\) enclosed zeros and its holomorphic discriminant \(\mathcal D\), taken to be one in degrees zero and one.
After substitution of \(M(t)\), each formal coefficient uses only finitely many derivatives at \((0,M^0,z)\), so they are all holomorphic on the same \(z\)-polydisk.

\begin{proposition}\label{separation}
For every direction \(a\) as in \sect{7.3}, the formal discriminant with \(\ell_i=a_it\), common nonconstant series \(M(t)\) and \eqref{eq:18} is not the zero series with coefficients holomorphic in \(z\) near zero.
\end{proposition}

In the example \(A_c(x,d)\) of \sect{1}, the reduced scalar is \(-x-d-x^4/c\).
The energy-dependent change \(d=(1+x)u\) gives the two nearby roots
\[
 x=-u+u^2-u^3+(1-1/c)u^4+O(u^5).
\]
Although they agree to third order, the first diagonal entries \(1/(-x-x^4/c)\) of the two inverses at \(d=0\) distinguish them immediately.
Indeed, the negative of this entry is the logarithmic derivative in \(d\) at zero, which determines an affine function of \(d\) up to a factor in \(x\) alone.
The same idea works for any finite number of variables, without a bound on the order of contact.

\begin{factorlemma}
Let \(P_\nu(x,d)\) be finitely many convergent germs at zero, affine in each \(d_n\), with
\(P_\nu(0,d)\not\equiv0\) and \(P_\nu(x,0)\not\equiv0\), where \(x\) is scalar.
If for each \(n\) the quotients
\(\partial_{d_n}P_\nu(x,0)/P_\nu(x,0)\) are pairwise distinct as meromorphic germs, then \(\prod_\nu P_\nu\) is square-free in the joint local ring.
\end{factorlemma}

\begin{proof}
An irreducible factor \(\Phi\) of the product must depend on at least one of the \(d_n\) even at \(x=0\).
Indeed, \(\Phi(0,d)\) is nonzero as a germ by hypothesis and has zero constant term.
For a variable \(d_n\) occurring in its first nonzero homogeneous part, differentiation lowers the order at \(x=0\), so \(\Phi\nmid\partial_{d_n}\Phi\).

It follows that \(\Phi\) divides no nonzero germ independent of \(d_n\).
Otherwise differentiating a factorization \(\Phi^r U\), with \(r>0\) and \(\Phi\nmid U\), would contradict primality of \(\Phi\) in the factorial ring of convergent germs.

Now \(P_\nu=A_\nu+d_n B_\nu\) with both coefficients independent of \(d_n\).
If \(\Phi^2\mid P_\nu\), differentiation gives \(\Phi\mid B_\nu\) and hence \(\Phi\mid A_\nu\), impossible since at least one coefficient is nonzero.
If \(\Phi\) divides both \(P_\nu\) and \(P_\eta\), eliminating \(d_n\) shows that it divides
\[
                   A_\nu B_\eta-A_\eta B_\nu .
\]
This expression is independent of \(d_n\) and is nonzero already when the other \(d_i\) vanish, by the quotient hypothesis.
\end{proof}

In the polygon the logarithmic derivatives in the lemma measure the response at one cusp to a source at that same cusp.
Varying a mean at a neighboring cusp changes this response by a term we can compute by reflection.
We establish the required nonvanishing first, then justify the use of the lemma at the singular energy in \sect{8.3}.

\subsection{Neighboring ideal vertices}\label{sec:8.1}

We normalize adjacent ideal vertices to \(A=\infty,\ B=0\), placing the other neighbor of \(A\) at \(1/2\).
Let \(h_n\) be the \(n\)-th positive trace at \(A\) and \(h_{B0}\) the mean trace at \(B\).
In the ideal Neumann problem at \(z=0\) we denote the form with means \(y^s\) by \(A_E(s)\).
We claim that at every positive frequency \(n\ge1\) the response to a mean source at \(B\) satisfies
\begin{equation}\label{eq:30}
                    h_n A_E(s)^{-1}h_{B0}^{\,t}
       \quad\text{is not identically zero near } s_0.
\end{equation}

The response may vanish at \(s_0\), but its apparent pole there is removable.
Since \(1-2s_0\ne0\), we may use \(\delta=\lambda-\lambda_0\) as a local coordinate.
The source \(h_{B0}^{\,t}\) annihilates the entire cusp space \(V_E\), and both off-diagonal blocks of \(A_E(s)\) in the splitting along \(V_E\) vanish at \(\delta=0\).
Eliminating the invertible complementary block thus leaves a source \(\delta f(\delta)\) on \(V_E\), with \(f\) holomorphic.
By \eqref{eq:19} the reduced matrix is \(\delta(-I+O(\delta))\), so cancelling \(\delta\) gives a holomorphic solution on \(V_E\) and then on the complement by substitution.

With the domain \(\Omega\) and single cut height \(Y\) of \sect{2}, the ideal positive-mode solutions are holomorphic by the contraction in \eqref{eq:7} and the mean impedance is \(s/Y\).
For \(-1<s<0\) we have the \(L^2\) problem at negative energy, with trivial kernel.
Analytic Fredholm theory gives a meromorphic inverse on \(\Omega\), so it suffices to prove nonvanishing somewhere on that real interval.

There we can compute the response to a source at \(B\) by reflection.
Let \(\Gamma\) be the full reflection group of the ideal polygon and \(\Gamma_B\) the stabilizer of \(B\).
For real \(\alpha>1\) we consider the series
\begin{equation}\label{eq:31}
 U(z,\alpha)=\sum_{\gamma\in\Gamma_B\backslash\Gamma}
           H(\gamma z)^\alpha,\qquad H(z)=\Im z/|z|^2,
\end{equation}
where \(z=x+iy\) temporarily denotes a point of the upper half plane.
The height \(H\) is invariant under the two reflections incident to \(B\).
One can see the reflection tiling by doubling the polygon to a complete sphere with cusp ends and lifting its two faces to the universal cover.

The open exterior half planes of distinct walls are disjoint.
Reading a reduced word from the last letter to the first therefore sends an interior point strictly into the exterior of the first wall.
For a vertex the same argument works on open exterior arcs of the boundary circle after removal of the terminal letters incident to that vertex.
In particular the two incident reflections generate its stabilizer and distinct marked vertices have disjoint orbits.

It follows that no term at \(A\) is centered at infinity.
Before exponentiation each has the form
\[
                   H(\gamma z)=c\,\frac{y}{(x-u)^2+y^2},\quad c>0.
\]
The two vertical reflections generate translation by one, so the terms occur in families with centers \(u+\mathbb Z\).
We claim that \emph{the integer family alone has \(c=1\), and every other family has \(c<1\)}.

Removing initial letters incident to \(B\) and terminal letters incident to \(A\) preserves \(c=\lim_{y\to\infty}yH(\gamma(x+iy))\).
If the word becomes empty, the possible centers are the orbit of zero under the two vertical reflections, exactly the integers.
Identical centers give identical cosets by the description of the stabilizer.

For a reflection \(R\) we have \(H(Rz)\le H(z)\) on the polygon side of its wall, strictly in the interior unless the wall contains \(B\).
Indeed, on sending \(B\) to infinity a nonincident wall becomes a semicircle and the height multiplier is the squared radius divided by the squared distance to its center.

For a nonempty remaining word these inequalities apply successively from its last letter, since the input at each step lies on the polygon side of the next wall.
For the first letter the limiting input vertex lies \emph{strictly} on that side.
Either the suffix sends \(A\) into an open exterior arc of a different wall, or the suffix is empty and the first wall is nonincident to \(A\).
As this wall is also nonincident to \(B\), the limiting multiplier is strictly less than one, tending to zero if the limiting input is \(B\).
This gives \(c<1\).

To sum over translation families we use disjointness of the open horoballs about images of \(B\) at a sufficiently high fixed height, by lifting the embedded cusp strip on the double.
A horoball \(H(\gamma z)>H_*\) has Euclidean diameter \(c/H_*\).
Tangency geometry therefore separates centers with \(c\ge v\) by at least \(v/H_*\) on the circle of period one.
Dyadic summation gives \(\sum_{u\bmod 1} c_u^\alpha<\infty\) for \(\alpha>1\).

On compact sets the translated kernels and their first two derivatives have a uniform summable bound after removal of \(c_u^\alpha\).
Hence \eqref{eq:31} and its differentiated sums converge normally.
At any other cusp the same argument works in the corresponding coordinates.
The diameters are bounded since these horoballs are disjoint from a high cusp neighborhood there, apart from a possible coincident horoball at \(B\).

The finite-center part is \(O(y^{1-\alpha})\) as \(y\to\infty\), by comparison of the translated decreasing kernel with its integral and supremum.
Thus \eqref{eq:31} is a Neumann solution of energy \(\alpha(1-\alpha)\) with decaying positive modes and a nonzero \(y^\alpha\) term only at \(B\).
By the mean equation the remaining means are multiples of \(y^{1-\alpha}\).

At \(A\) the period-one extension has Fourier coefficient of frequency \(n>0\) at height \(Y\) equal to
\begin{equation}\label{eq:32}
  \left(\int_{\mathbb R}\frac{Y^\alpha e^{-2\pi i n x}}
                  {(x^2+Y^2)^\alpha}\,dx\right)
            \sum_{u\bmod 1} c_u^\alpha e^{-2\pi i n u}.
\end{equation}
The integral is strictly positive by the gamma integral and positivity of the Gaussian Fourier transform.
The translation sum is real by reflection and tends to one as \(\alpha\to+\infty\).
Indeed the integer family contributes one, and for \(\alpha\ge2\) each remaining term tends to zero under the summable majorant \(c_u^2\).
There is no need for a uniform gap below the maximal weight.

Only the translation sum enters this limit.
It is holomorphic for \(\Re\alpha>1\), hence cannot vanish identically on \(1<\alpha<2\).
We may therefore return to \(s=1-\alpha\in(-1,0)\) within our original bounded energy region, with the same cut height throughout.

At such an \(s\), the restriction of \eqref{eq:31} solves \eqref{eq:5} with source a nonzero multiple of \(h_{B0}^{\,t}\).
Indeed \(\partial_y-s/Y\) at \(Y\) annihilates the decaying mean and gives \((2\alpha-1)Y^{\alpha-1}\) on \(y^\alpha\).
The half-strip cosine trace differs from \eqref{eq:32} only by a nonzero normalization.
This yields \eqref{eq:30} by meromorphic continuation of the inverse, without continuing a cusp form through the continuous spectrum.

\subsection{Distinguishing the diagonal Green entries}\label{sec:8.2}

A finite list of positive traces at \(A\) detects the whole cusp space.
Indeed, if all positive traces vanish, the decaying-mode condition and zero mean give vanishing on the strip, hence everywhere by unique continuation.
The kernels of the initial lists decrease in a finite-dimensional space, so we can take one \(N\) making the first \(N\) traces jointly injective for both parities.

Let \(H\) be this list, in the appropriate sine or cosine basis.
At \(t=0\) with unperturbed positive modes, the Green matrix in sector \(\nu\) is
\[
          G_\nu(\lambda,z)=H A_\nu(\lambda,z)^{-1}H^t .
\]
Here \(A_\nu\) is the form \eqref{eq:5} with \eqref{eq:18} and the ideal data.
The matrices are meromorphic near \(\lambda_0\), with the complementary inverse bounded near \(z=0\).

At \(z=0\) the two even forms agree at every nearby energy.
The model of \sect{1} illustrates how to distinguish two families with this property.
In \(A_c(x,0)\) let \(c=1-j\eta\) for \(j=1,2\).
At \(\eta=0\) the off-diagonal entry of either inverse is \(x/(1+x^3)\), and
\[
 \left.\partial_\eta\big(A_{1-j\eta}(x,0)^{-1}\big)_{11}\right|_{\eta=0}
      =j\left(\frac{x}{1+x^3}\right)^2 .
\]
Both derivatives extend across \(x=0\) and vanish there, yet they distinguish the two families as germs.

On the polygon we vary only the mean parameter \(z_B\) and measure the resulting change in the diagonal entry at \(A\).
Differentiation of the inverse gives
\begin{equation}\label{eq:33}
 \left.\partial_{z_B}(G_{E_\epsilon})_{nn}\right|_{z=0}
   =\rho_\epsilon(s)(1-2s)Y^{-2s}
             \big(h_n A_E(s)^{-1}h_{B0}^{\,t}\big)^2.
\end{equation}
The prefactor is the derivative of the mean impedance, given by the Wronskian on \(F_s+\rho_\epsilon z_B F_{1-s}\).
The minus sign in \eqref{eq:5} cancels the sign from differentiating the inverse, and symmetry gives the same response in both directions between \(A\) and \(B\), hence the square.

By \eqref{eq:30} the product of the first \(N\) responses is a nonzero holomorphic germ.
Hence there is a regular energy arbitrarily close to \(\lambda_0\) at which none of them vanishes.
For each of these modes the two even derivatives are then nonzero with ratio \(\rho_+/\rho_-\ne1\), while the odd diagonal is independent of \(z_B\).

At this energy each difference of diagonal entries for a given mode is either nonzero at \(z_B=0\) or has a simple zero there.
A single sufficiently small nonzero \(z_B\) in the common polydisk, with all other parameters zero, therefore separates all the pairs at once.
For this fixed \(z\) the entries are consequently distinct as meromorphic germs at \(\lambda_0\).

\subsection{The determinant at the cusp energy and the change of variables}\label{sec:8.3}

\begin{proof}[Proof of Proposition~\ref{separation}]
With \(z\) fixed as in \sect{8.2}, we vary the first \(N\) impedances at \(A\) by common increments \(\mathbf d=(d_1,\ldots,d_N)\) and write \(D=\operatorname{diag}(d_n)\).
Let \(K_\nu(\lambda,\mathbf d)\) be the reduction of \(A_\nu-H^t D H\) to the cusp space and \(\mathcal F(\lambda,\mathbf d)\) the product of the three reduced determinants.
To apply the separation lemma with \(x=\lambda-\lambda_0\), we must retain the zeros at the central energy while making the dependence on each \(d_n\) affine.

No factor \(\lambda-\lambda_0\) persists under all the changes in \(\mathbf d\).
Along \(D=\eta I\) the linear coefficient in \(\eta\) of \(K_\nu(\lambda_0,\eta\mathbf 1)\) is minus the trace Gram matrix on the kernel, since both off-diagonal blocks vanish at \(\eta=0\).
The Gram matrix is real positive definite on each nonempty kernel by injectivity, even though the complementary problem may be complex.
Thus \(\mathcal F(\lambda_0,\eta\mathbf 1)\ne0\) for small nonzero \(\eta\).

At a nearby regular energy the relative determinants for the finite-rank perturbations have product
\begin{equation}\label{eq:34}
               \prod_\nu \det(I-D G_\nu(\lambda,z)).
\end{equation}
The poles of \(G_\nu\) prevent direct use of this expression at the cusp energy.
To see which factors clear the poles, we adjoin \(N\) variables to the form in each sector, obtaining
\[
 \begin{pmatrix} A_\nu & -H^t\\ -DH & I \end{pmatrix}.
\]
The Schur complement of the identity block is \(A_\nu-H^tDH\), even for singular \(D\).
To work throughout with finite determinants we first eliminate the fixed complement of the cusp space and denote the determinant of the remaining matrix by \(P_\nu\).

If \(G_{\nu,\perp}\) denotes the Green matrix computed on the fixed complement, the auxiliary block is now \(I-DG_{\nu,\perp}\).
Boundedness of the complementary inverses gives \(\|DG_{\nu,\perp}\|<1/2\) on a common neighborhood of \((\lambda_0,0)\), so we can eliminate this block even at the center.
The remaining block is \(K_\nu(\lambda,\mathbf d)\).

At a regular energy we can equally well eliminate the cusp block \(K_\nu(\lambda,0)\) first, leaving \(I-DH A_\nu^{-1}H^t=I-DG_\nu\).
The two evaluations of the finite determinant give
\[
 \begin{aligned}
 P_\nu(\lambda,\mathbf d)
   &=\det K_\nu(\lambda,\mathbf d)\det(I-DG_{\nu,\perp}(\lambda,z))\\
   &=\det K_\nu(\lambda,0)\det(I-DG_\nu(\lambda,z))
       \qquad(\lambda\ne\lambda_0).
 \end{aligned}
\]
The first line exhibits \(P_\nu\) as a holomorphic unit times the reduced determinant.
In the second line each \(d_n\) occurs in only one row, so \(P_\nu\) is affine in each variable separately, also at \(\lambda_0\) by holomorphy.
Its logarithmic derivative in \(d_n\) at \(\mathbf d=0\) is the meromorphic germ \(-(G_\nu)_{nn}\).

The trace Gram matrices give the first nonvanishing hypothesis of the separation lemma, \eqref{eq:19} gives the second, and \sect{8.2} gives distinct quotients.
Removing the complementary units from the square-free product \(\prod_\nu P_\nu\) shows that \(\mathcal F\) is square-free in the joint local ring.

Suppose now that the formal discriminant of Proposition~\ref{separation} vanished identically.
By the identity theorem every coefficient would vanish throughout the common \(z\)-polydisk, in particular at our fixed choice.
Applied to the \emph{discriminant functional}, the identity lemma of \sect{7.3} would then give zero discriminant at \(t=0\) after every small flow \eqref{eq:28}.

The resulting cluster polynomial in \(\lambda\) is the Weierstrass polynomial of \(\mathcal F(\lambda,\mathbf d(\lambda,u))\) at \(\lambda_0\), since both constructions count the same zeros with multiplicity.
Identically zero discriminant means that this polynomial has a repeated factor over the fraction field of the convergent parameter germs in \(u\).
Gauss's lemma and factoriality of the convergent power series ring (by Weierstrass preparation) give a repeated monic factor over the ring itself.

Since the polynomial specializes at \(u=0\) to \((\lambda-\lambda_0)^{B_*}\), the positive-degree factor must vanish at the base point and is a nonunit in the joint germ.
The biholomorphism \eqref{eq:29} carries its multiplicity back to \(\mathcal F\), contradicting square-freeness.
\end{proof}

\subsection{The pair of odd signs}\label{sec:8.4}

Neither odd sign has a mean, and the two physical impedances in \eqref{eq:24} agree to every algebraic order in \(\ell\).
For each fixed positive mode \(n\) their first difference has size \(e^{-2\pi^2 n/\ell}\), by \eqref{eq:23}, \eqref{eq:24} and the nonzero derivative after \eqref{eq:26}.
To detect it we retain the reflection multipliers \(R_\epsilon(q_i^n)\), treating the \(q_i\) as independent small variables.

For the discriminant of this pair we use the same outer disk for inputs and inner circle for roots, shrinking both if necessary.
The uniform estimates of \sect{7} keep the contour and complementary inverses valid on a common neighborhood for the auxiliary parameters and any fixed finite list of flows.

Suppose a repeated branch in the direct sum persists down to zero length with limit \(\lambda_0\).
The discriminant then vanishes on the upper input at the physical \(\mathbf q(t)\).
By the second assertion of the identity lemma each coefficient in \(\mathbf q\) vanishes formally.
The first assertion applies to each such coefficient, and joint holomorphy lets us sum the Taylor series again.
Thus at \(t=0\) the discriminant vanishes for every small \(\mathbf q\) after arbitrary finite common flows.

At \(\mathbf q=0\) the two problems coincide.
For a single odd sector the pairwise hypotheses of the separation lemma are vacuous, and trace injectivity still excludes a pure energy factor.
The argument of \sect{8.3} therefore gives a small common flow \eqref{eq:28} at \(A\) making the roots of the single problem simple.

For a sufficiently small such flow, each simple kernel line has a nonzero trace among the first \(N\) at \(A\), by continuity of the reduction and injectivity on the original kernel.
For a vector \(u\) spanning one of these lines, let \(k\le N\) be its first nonzero trace index.
As \(q_A\) varies with all other \(q_i=0\), the lower modes can change before mode \(k\) does.
Taken alone, however, those changes leave the root and vector fixed \emph{exactly}, because all the corresponding trace functionals annihilate \(u\).

Higher indices first enter above degree \(k\), and mixed terms involving index \(k\) and a lower change cost at least \(k+1\) powers of \(q_A\).
Thus in degree \(k\) the difference of the two root expansions is, up to sign and a nonzero simple-root denominator,
\begin{equation}\label{eq:35}
        -4\cos(\pi s)\,
           \left.\partial_R\big(\mathcal T_k(R)m_k\big)\right|_{R=1}
                   h_k(u)^2.
\end{equation}
Indeed differentiation of \eqref{eq:5} against \(u\) gives this expression, with \(m_k\) the perturbed input at the root.
The denominator is nonzero because a simple determinant zero of a symmetric form has nonzero bilinear energy derivative on any nonzero kernel vector, by the rank-one adjugate formula for \eqref{eq:1}.

The coefficient \(-4\cos(\pi s)\) from \eqref{eq:23} is nonzero near \(s_0\), and the impedance derivative stays nonzero by \eqref{eq:26} and smallness of the flow on the finite list.
Each matching pair thus separates for all sufficiently small nonzero \(q_A\), even though the index \(k\) may differ from pair to pair.
There are only finitely many pairs, and roots already distinct at \(q_A=0\) stay distinct.
One choice of \(q_A\) therefore makes the product discriminant nonzero, a contradiction.

\section{Recovery of the geometric phases and proof of Theorem 1}\label{sec:9}

Proposition~\ref{separation} gives a nonzero formal discriminant for each product of the two even problems with one odd problem.
Its phase parameters were independent and close to zero.
On a geometric ray they lie on the unit circle at real energies, and their energy derivatives grow with \(T\).
The passage to the ray therefore involves two different issues.
The substitution might annihilate the first nonzero coefficient, and even if that coefficient survives, the remainder must be controlled as the phases wind.

\subsection{A nonzero coefficient on geometric rays}

We separate the value of the phase from its variation with energy by imposing
\begin{equation}\label{eq:36}
 I_i=\rho_\epsilon(s)z_i
       \exp\!\big(2i(r(\lambda)-r_0)b_i\big) U_i,\qquad
 r(\lambda)=\sqrt{\lambda-1/4},
\end{equation}
where \(z_i\) specifies the phase at \(\lambda_0\) and \(b_i\) controls its variation away from \(\lambda_0\).
For the moment the \(b_i\) are independent.
At regular \(z\) the kernel at zero length and the derivative \eqref{eq:19} are unchanged.
For fixed \(b=(b_i)\) a sufficiently small energy disk gives a formal expansion of the cluster discriminant using the common positive-mode series,
\[
                      \sum_{j\ge0}t^j C_j(a,b,z).
\]

Each \(C_j\) is polynomial in \(a,b\) and rational in \(z\), with denominators depending only on \(z\).
The exponential in \eqref{eq:36} might seem to preclude polynomial dependence on \(b\).
What matters is that each contour integral defining a coefficient uses only finitely many energy derivatives at \(\lambda_0\).

The core is analytic in the squared lengths, and each order of a positive-mode expansion in \(a_it\) contributes only powers of \(a_i\).
At the center each energy derivative of the multiplier in \eqref{eq:36} is \(z_i\) times a polynomial in \(b\).
The order-zero complementary inverse there is rational in \(z\) by \sect{6.3}, and differentiating the inverse involves only products of that inverse and derivatives of the form.

For the formal determinant product \(D_0+\sum_{j>0}t^j D_j\), the leading term of \(D_0\) in energy is \((-(\lambda-\lambda_0))^{B_*}\) by \eqref{eq:19}.
The terms of positive order in the logarithmic derivative come from the formal logarithm of \(1+\sum_{j>0}t^j D_j/D_0\).
At each fixed order the quotients have finite pole order, so the power-sum integrals are residues at the center determined by finitely many derivatives.
Newton's identities and the polynomial discriminant preserve this dependence.
In particular, all regular parameters give evaluations of the same rational expressions.

We take the first nonzero coefficient \emph{before} specializing any of the parameters, that is,
\[
 k=\min\{j\ge0:C_j\ne0\ \text{in }\mathbb C(z)[a,b]\}.
\]
The set is nonempty by Proposition~\ref{separation}, since even after setting \(b=0\) and fixing any one direction with rationally independent reciprocals, some coefficient is nonzero as a germ in \(z\).
This specialization need not detect the first such coefficient.

We claim that outside a proper analytic exceptional set of \(a\in(1,2)^m\) the phases \(z_i=a_i^{-2ir_0}\) are regular and
\begin{equation}\label{eq:37}
     C_k\big(a,(T-\log a_i)_i,(a_i^{-2ir_0})_i\big)
\end{equation}
is a nonzero polynomial in \(T\).

Regularity follows generically from the nonzero polynomial of \sect{6.3}, since each phase ranges independently over an open arc.
For \(C_k\), clearing denominators and grouping terms gives a numerator of the form \(\sum_{\mu,\nu}a^\mu z^\nu P_{\mu\nu}(b)\).
After the substitution in \eqref{eq:37}, already at \(T=0\) this becomes
\[
 \sum_{\mu,\nu} e^{(\mu-2ir_0\nu)\cdot x}P_{\mu\nu}(-x),
 \qquad x_i=\log a_i .
\]
The exponents are distinct because \(r_0>0\), and at least one coefficient polynomial is nonzero.

These exponentials are linearly independent over polynomials on an open box.
Along a generic line their exponents \(\gamma\) are distinct, and the chosen nonzero coefficient remains nonzero as a polynomial on the line.
For each unwanted exponent \(\gamma\) a sufficiently high power of \(\partial_v-\gamma\), with \(v\) the line parameter, annihilates its term.
Conjugation by the desired exponential turns each \(\partial_v-\gamma\) into a derivative plus a nonzero scalar, invertible on polynomials of bounded degree.
The numerator therefore cannot vanish identically, proving the claim.
The excluded sets here and in \sect{6.2} are null and meagre by the zero-set theorem for nonzero real analytic functions, applied to squared moduli when needed.

\subsection{Uniformity on the shrinking energy disk}

For a direction \(a\) outside these exclusions, suppose a repeated branch of the product tends to \(\lambda_0\).
Regularity allows us to sample the actual phase as in \eqref{eq:20} with \(\tau=1\).
At the resulting times let
\[
     z_{i,T}=e^{2ir_0 T}a_i^{-2ir_0},\qquad b_{i,T}=T-\log a_i.
\]
These parameters make \eqref{eq:36} exactly the physical condition \eqref{eq:15} as a function of energy.
By \eqref{eq:21} the vector \(z_T\) differs from the one in \eqref{eq:37} by \(O(Tt^2)\).

The convergence of \(z_T\) controls the phases only at the central energy.
To offset the growth of \(b_T\) we restrict to \(|\lambda-\lambda_0|\le R_T=c/(1+T)\), where the increments in the exponent are \(O(c)\).
For \(c>0\) sufficiently small, the mean multipliers at zero length thus stay in a fixed small regular neighborhood of their limiting values at the center.
The complementary inverse is uniformly bounded there.

The radius of this disk shrinks, but the Taylor bound for the reduced matrix can be taken independent of \(T\).
Indeed, with the values of the mean multipliers held fixed, \eqref{eq:19} gives the zero-length reduction
\[
             -(\lambda-\lambda_0)I+O(|\lambda-\lambda_0|^2)
\]
uniformly in these values, since every kernel vector has zero mean traces.
We may now insert the values from \eqref{eq:36} separately at each point of the disk, without ever differentiating the rapidly varying phases in this estimate.

The three estimates in \sect{6.3} for the core, the positive-mode impedances and the mean data at the cut are uniform in this same neighborhood.
Restoring the lengths therefore changes the reduction by \(O(t^2)\) throughout the shrinking disk.
More generally, with the multipliers in \eqref{eq:36} fixed pointwise, the expansion through any fixed degree \(j\) has uniform remainder \(O_j(t^{j+1})\).
Indeed the estimates of \sect{7.1} hold on the original energy disk and the physical correction in \eqref{eq:24} is exponentially small.
The core and mean basis depend analytically on the squared lengths, and both division by the trace denominators and inversion on the complement are holomorphic on a common neighborhood of the compact set of limiting data.

With \(B_*=2\dim V_E+\dim V_O\) as in \sect{8}, the reference product is
\((-(\lambda-\lambda_0))^{B_*}(1+O(|\lambda-\lambda_0|))\)
uniformly on the disk, so \(\lambda_0\) is its only zero there.
On the boundary the reference and physical products \(D_0,D\) satisfy
\[
 |D_0|\ge c'R_T^{B_*},\qquad
 \left|\frac{D-D_0}{D_0}\right|\le C t^2R_T^{-B_*}=o(1),
\]
because \(B_*\) is fixed and \(t=e^{-T}\).
Rouch\'e's theorem counts \(B_*\) zeros of the physical product inside, with multiplicity.
We claim that their discriminant is
\begin{equation}\label{eq:38}
         t^k C_k(a,b_T,z_T)+O\big(t^{k+1}(1+T)^{C'_k}\big).
\end{equation}

The argument principle for the power sum \(p_j\) of the enclosed roots of \(D\) involves a logarithmic derivative.
To avoid differentiating a remainder on the shrinking circle, we integrate by parts before expanding.
The quotient \(D/D_0\) stays near one there and hence has a single-valued logarithm along the circle.
Since the reference roots all equal \(\lambda_0\), for \(j\ge1\) we obtain
\[
 p_j-B_*\lambda_0^j
 =-\frac{j}{2\pi i}\int_{|\lambda-\lambda_0|=R_T}
   \lambda^{j-1}\log(D/D_0)\,d\lambda .
\]

On the circle we expand the logarithm in \((D-D_0)/D_0\) through degree \(k\) in \(t\), using the uniform determinant expansion.
Each division by \(D_0\) costs \(O(R_T^{-B_*})\).
At most \(k+1\) divisions are needed to bound the discarded terms, since the remaining geometric series is uniformly bounded.
The error is therefore \(O_k(t^{k+1}R_T^{-C})\) for some finite \(C\).

The coefficients of the power sums are precisely the residues computed above.
Newton's identities and the discriminant involve only fixed polynomial operations, so the loss remains a fixed power of \(R_T^{-1}\).
For \(j<k\) the identity \(C_j=0\) holds in \(\mathbb C(z)[a,b]\) and hence at every regular \((a,b_T,z_T)\), however large \(b_T\) becomes.
Since \(R_T^{-1}=(1+T)/c\), this proves \eqref{eq:38}.

Replacing \(z_T\) in that formula by the phases in \eqref{eq:37} costs another \(O(t^{k+2}(1+T)^{C''_k})\) by \eqref{eq:21} and regularity.
After division by \(t^k\) the leading term is a nonzero polynomial in \(T\), which dominates the exponentially decaying error.
The physical discriminant is consequently nonzero for all sufficiently late members of the sequence.

By \eqref{eq:21} the repeated root lies inside the disk, since \(t^2=o(R_T)\).
Within a single sector a kernel of dimension at least two gives a determinant zero of order at least two by multilinearity.
For a root shared by two sectors each determinant contributes at least one to the order.
Both alternatives contradict \eqref{eq:38}, and \sect{8.4} has already excluded repetition in the sum of the two odd sectors.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
For the fixed internal length \(d\), the exceptional directions form a countable union \(Z_d\) of proper real analytic zero sets.
They arise from rational relations among the reciprocals, the threshold discriminant and the exclusions of \eqref{eq:37} for both products at every cusp energy.
All these exclusions can be made once \(P_0\) is fixed, before considering any branch.

For every \(a\in(1,2)^m\setminus Z_d\) the hexagons and seam identifications give an analytic family for all \(t>0\).
A repeated germ anywhere on the ray would continue in its original sectors across every compact positive interval by \sect{1.1}, hence to arbitrarily small positive \(t\).
Its finite limit from \sect{5} is impossible below or at threshold by \sect{6}, and above threshold by \sects{6}{9}.

Local analytic labelling on a countable exhaustion of \((0,\infty)\) leaves only countably many coincidences.
At every other \(t\) the \emph{entire} spectrum is simple.
Repetition on the unfolded surface is exactly failure of joint simplicity on the polygon.
Consequently any such point suffices for the transfer in \sect{1.2} to the \(2m-3\) independent hexagon lengths of \sect{2}.
The same point in the \(6g-6\) Fenchel--Nielsen coordinates proves the theorem.
\end{proof}

For \(g=2\) the single hexagon has three external half cuffs and no internal length to choose.
Its ideal triangle limit has only the simple Neumann constant below \(1/4\), with nonzero mean at every end, and neither parity admits a threshold solution by \sect{4.1}.
The third vertex still supplies the normalization of \sect{8.1}.
Thus the same ray and transfer arguments recover the genus-two conclusion of \cite[Theorem~1]{WP} directly.

\section{A nonseparating twist in genus three}\label{sec:10}

Generic simplicity leaves open how a particular multiple eigenvalue splits under a single twist.
The complete-graph construction of \cite{CCV} gives a closed genus-three surface with a triple first positive eigenvalue.
We specify the seam identifications, hold all six lengths fixed and twist only the cuff \(AB\).
One branch moves on the scale of the first transmitted harmonic.
To see what happens to the other two, we will need the second harmonic and the symmetries that survive the twist.

\begin{proposition}\label{twist}
For every sufficiently small \(d>0\) take four identical pairs of pants with all cuffs of length \(d\), indexed by \(A,B,C,D\), one cuff per edge of the tetrahedron graph \(K_4\).
Glue each cuff by the orientation-reversing isometry matching the seam feet with the same third vertex label.
The closed genus-three surface has a triple first positive eigenvalue
\(\lambda_d=(2/\pi^2)d+o(d)\).
In a fixed full-mass orthonormal frame on that triple space, the trace-free Schur form at this energy after twisting \(AB\) by \(\tau\) turns has expansion
\begin{equation}\label{eq:39}
 \begin{aligned}
 K_0(\tau)&=   \beta_d(1-\cos(2\pi\tau))\,(vv^t-I_3/3)+E_d(\tau),\\
 |\beta_d|&\asymp d^2 q,\quad
 \sup_\tau\|E_d(\tau)\|_F\le Cq^2/d,\quad
 q=e^{-2\pi(\pi/d-2Y)} .
 \end{aligned}
\end{equation}
Here \(v\) is a real unit vector, the trace-free part of a matrix means subtracting its scalar trace average, and \(\|\cdot\|_F\) is the Frobenius norm.
In particular the error is strictly smaller than the norm of either nonzero first complex Fourier coefficient of the displayed main term for all sufficiently small \(d\).
The Fenchel--Nielsen displacement is \(d\tau\).

Put \(Q=e^{-2\pi^2/d}\), so \(q=e^{4\pi Y}Q\), and write
\[
 s_j=1-\cos(2\pi j\tau),\qquad D_j=d^2Q^j/\pi^4 \quad (j=1,2).
\]
{\interlinepenalty=10000
For all sufficiently small \(d>0\), simultaneously for every real \(\tau\), exactly three levels counted with multiplicity lie in \(|\lambda-\lambda_d|<q\).
Their displacements in decreasing order are
\[
 (64+o(1))s_1D_1,\qquad (256+o(1))s_2D_2,\qquad
 (-32+o(1))s_2D_2,
\]
with errors in the coefficients uniform as \(d\to0\). A vanishing \(s_j\) gives an exact zero displacement in that sector.
Each displacement is a real analytic function of its displayed \(s_j\) on \([0,2]\).
Its derivative there is respectively
\((64+o(1))D_1\), \((256+o(1))D_2\) and \((-32+o(1))D_2\), uniformly.}
Modulo one turn, the triple persists at \(0\), exactly two levels stay at \(\lambda_d\) at \(1/2\), and all three are simple at every other angle.
In particular, at \(1/4\) the three shifts are componentwise asymptotic to
\((d^2/\pi^4)(64Q,512Q^2,-64Q^2)\).
\end{proposition}

Two elementary examples explain why the Fourier estimate \eqref{eq:39} needs care.
For \(a=(1,i)^t\), both \(aa^*\) and \((aa^*)^t\) have rank one but their sum is \(2I_2\).
Retaining just one orientation can therefore suggest a positive lower bound for a trace-free coefficient that actually vanishes.

A change of frame can itself introduce angular dependence.
For a planar rotation \(R(\theta)\), the matrix
\[
             R(\theta)\operatorname{diag}(1,-1)R(\theta)^t
\]
varies with \(\theta\) while its eigenvalues stay fixed.
Scalarity of the full compressed derivative on an unsplit eigenspace is independent of the frame.
We therefore sum both orientations in a fixed frame on the original triple and estimate the tail in the same norm before restoring the energy variable to count roots.

The two exponentials in Proposition~\ref{twist} distinguish the full length scale from the distance between cuts.
Here \(Q\) is the quantity called \(q\) in \eqref{eq:23} at \(\ell=d\), while \(q\) in \eqref{eq:39} includes the factor \(e^{4\pi Y}\) from the two cuts.

\subsection{Geometry and the triple}\label{sec:10.1}

The surface has area \(8\pi\), and \(AB\) is nonseparating since deleting this edge leaves the graph connected.
The two seam feet on each cuff are opposite, so matching the labels determines the gluing unambiguously.

Every permutation of the four labels acts by isometries.
On each pair of pants the two congruent right hexagons, interchanged if necessary, give the orientation-preserving isometry realizing the induced bijection of cuffs.
It is unique because it must carry the common perpendiculars and their labelled endpoints to one another.
Its boundary restrictions commute with the gluings by orientation and agreement at either seam foot.
All these actions preserve the cuts, as does simultaneous reflection in the seams.

In \eqref{eq:10} with \(w=1\), the four piece constants split into the global constants and \(W=\{x\in\mathbb R^4:\sum x_i=0\}\).
For a permutation-invariant complement to the piece constants we may take functions of zero integral on each core.
The reduced matrix commutes with all permutations at every energy in the small disk and therefore has a common diagonal and a common off-diagonal entry.

It follows that the restriction to \(W\) is scalar at every such energy.
Since \(\mathcal L|_W=4I\), \eqref{eq:10} gives a simple zero of this scalar at \(\lambda_d\) where the other block is nonzero.
The kernel is thus equivariantly identified with \(W\), giving an exact triple.
On a larger circle in \(\lambda/d\) enclosing both graph levels, \eqref{eq:10} counts four roots in all.
The remaining root belongs to the constant, so the triple is first positive.

Every invariant symmetric form on \(W\) is scalar.
Consequently extension to the surface is a scalar multiple of an isometry from Euclidean \(W\) in the full mass norm, with squared norm factor tending to \(2\pi\) by \eqref{eq:6} and \eqref{eq:10}.
The simultaneous seam reflection fixes the constant coordinates, hence acts trivially on the triple.

At \(\lambda_d\) the complementary inverse on the core costs \(O(1/d)\).
After the uniformly bounded elimination in \eqref{eq:10} only the one-dimensional constant block of size comparable to \(d\) remains outside the kernel.
The lifted kernel and the other blocks in these triangular coordinates give a uniformly conditioned splitting.

We measure the coordinate on each bank of \(AB\) from the seam to \(C\), so the untwisted gluing is \(x\mapsto-x\).
Seam reflection makes all sine traces of the triple vanish.
The transposition \((CD)\) preserves orientation on each pair of pants and interchanges the seam feet, hence acts by a half turn on both cuts.
The first cosine trace functionals on \(W\) are therefore represented by vectors on its negative line, spanned by \(v=(0,0,1,-1)/\sqrt2\) in the order \(A,B,C,D\).
For their columns \(a_d v,b_d v\) in full-mass orthonormal coordinates we will need the estimate
\begin{equation}\label{eq:40}
                       |a_d|,\ |b_d|\asymp d.
\end{equation}

\subsection{The first two Fourier coefficients on each side}\label{sec:10.2}

To determine the size and sign of these traces, let \(u_d\) be the lift of \(\xi\in W\) under the full-mass isometric identification.
Its core constants \(x_{i,d}\) tend to \(x_i=\xi_i/\sqrt{2\pi}\).
On the core of \(A\) the complementary estimate for \eqref{eq:10} gives \(u_d-x_{A,d}=O(d)\) in \(H^1\).

The first correction \((u_d-x_{A,d})/d\) tends modulo constants to a function \(U_A\) on the complete three-punctured sphere.
With \(\mu=2/\pi^2\), it satisfies
\begin{equation}\label{eq:41}
 \Delta U_A=\mu x_A,\qquad
 (U_A)_{Aj,0}(y)=\frac{x_j-x_A}{\pi}y+\mu x_A\log y+\text{constant},
                 \quad j=B,C,D,
\end{equation}
with decaying nonconstant modes.

Indeed, subtracting the constant and dividing the core equation by \(d\) gives an interior source tending to \(\mu x_A\).
By \eqref{eq:8} and its energy correction, the mean derivative at the cut tends to \((x_j-x_A)/\pi+\mu x_A/Y\), exactly the derivative in \eqref{eq:41}.
Variations of order \(d\) in the mean traces make no contribution to this limit, since the mean matrix is itself \(O(d)\).

The off-diagonal positive modes divided by \(d\) tend to zero in form norm by \eqref{eq:9}, and the same-side positive impedances converge by \eqref{eq:7}.
Invertibility of the limiting form on the subspace of functions with zero core integral gives strong \(H^1\) convergence up to a constant in the identifications of \sect{2}.
Testing also against constants gives the full limiting weak equation, with compatibility condition \(\sum_{j\ne A}(x_j-x_A)/\pi=-2\pi\mu x_A\).

Extension by the Fourier solutions gives \eqref{eq:41}, unique modulo constants since a difference extends to an \(L^2\) harmonic function.
In particular every fixed positive trace coefficient of the divided remainder converges.
Interchanging \(A\) and \(B\) gives the other bank.

The nonvanishing in \eqref{eq:40} has a geometric explanation independent of the computation of the coefficients.
For the vector \(v\) we have \(x_A=0\), so \(U_A\) is harmonic.
In the cusp coordinate \(e^{2\pi i(x+iy)}\), \eqref{eq:41} shows that \(\partial U_A\) on the compactified sphere has simple poles at \(AC,AD\) with opposite nonzero residues and is holomorphic at \(AB\).
Such a differential has no zeros, as one sees by moving the poles to zero and infinity.
Its nonvanishing at \(AB\) forces a first harmonic, necessarily a cosine by reflection, and the same holds on \(B\).

For the exact constants we turn to the classical modular discriminant
\[
 \Delta_{\mathrm{mod}}(z)=e^{2\pi i z}\prod_{n\ge1}(1-e^{2\pi i n z})^{24},
 \qquad F(z)=\log\big((\Im z)^6|\Delta_{\mathrm{mod}}(z)|\big).
\]
The weight-twelve transformation law of the product (equivalently the Dedekind eta transformation law) makes \(F\) invariant under the modular group.
Its real product coefficients give invariance under \(z\mapsto-\bar z\), and absence of zeros in the upper half plane gives \(\Delta F=6\).

The limiting pair of pants is the seam double of the triangle \(\infty,0,1\) with vertices labelled \(AB,AC,AD\).
At the cusp \(AB\) we write \(z=2w,\ w=x+iy\), so that the seam leading to \(C\) lies at \(x=0\).
Let \(F_B,F_C,F_D\) denote \(F\) evaluated at \(2z,z/2,(z+1)/2\), respectively.
Each function is even under all three side reflections, since the corresponding change of variable conjugates the maps \(z\mapsto-\bar z,\,2-\bar z,\,\bar z/(2\bar z-1)\) to integral anti-M\"obius maps of determinant \(-1\).

At cusp \(Aj\), \(F_j\) has affine slope \(-8\pi\) in height, the other two \(-2\pi\), and each has log term \(6\log y\).
Indeed, using \(z=2w,-1/(2w),1-1/(2w)\) in turn, the argument for \(F_j\) is modularly equivalent to one of height \(4y\), and the other two to arguments of height \(y\).
Matching these slopes and the logarithmic terms in \eqref{eq:41} yields
\begin{equation}\label{eq:42}
          U_A=\sum_{j=B,C,D}\frac{x_A-3x_j}{18\pi^2}\,F_j
                    +\text{constant}.
\end{equation}
The coefficients sum to \(x_A/(3\pi^2)\) and give exactly \eqref{eq:41}.

At \(AB\) the first two cosine terms of \(F_C\) are \(-24e^{-2\pi y}\cos(2\pi x)\) and \(-36e^{-4\pi y}\cos(4\pi x)\) by expansion of the product logarithm.
Of these two coefficients \(F_D\) reverses just the first sign, and \(F_B\) starts at index four.
Thus the first two trace coefficients of \(u_d\) on \(A\), divided by \(d\), have limits
\begin{equation}\label{eq:43}
 \frac{4(x_C-x_D)}{\sqrt2\,\pi^2}e^{-2\pi Y},\qquad
 -\frac{\sqrt2(5x_A+3x_B)}{\pi^2}e^{-4\pi Y},
\end{equation}
in the basis \(\sqrt2\cos(2\pi n x)\).
In particular \(a_d/d\) and \(b_d/d\) both tend to \(2\sqrt2\,\pi^{-5/2} e^{-2\pi Y}\), giving \eqref{eq:40} with a common sign.

\subsection{The first harmonic on the triple}\label{sec:10.3}

Twisting leaves the two-mean map \eqref{eq:8} and its energy dependence unchanged, so we retain both channels in the unperturbed form.
Only the off-diagonal positive modes vary with the angle.
By \eqref{eq:9} and the trace inequality their total change in \eqref{eq:5} is \(O(q)\) in form norm, of which the indices \(n\ge2\) account for \(O(q^2)\).

On the triple the two orientations of the first mode together contribute
\[
          2 c_1 a_d b_d(1-\cos(2\pi\tau))vv^t .
\]
Here \(c_1\) is the transmission in \eqref{eq:9} at \(\lambda_d\), and the sign comes from the subtraction in \eqref{eq:5}.
Since \(q=o(d)\), the complementary inverse of size \(O(1/d)\) gives an elimination error \(O(q^2/d)\) in \eqref{eq:1}, uniformly over a full turn.
Taking the trace-free part gives \eqref{eq:39} with \(\beta_d=2c_1a_db_d\).
Each first complex coefficient has norm \(|\beta_d|\sqrt{2/3}/2\), so the ratio of the \(L^2([0,1])\) error bound to this norm is \(O(q/d^3)\to0\).

We now allow the energy to vary, writing \(\lambda=\lambda_d+\Delta\) with \(|\Delta|\le C_*q\) for fixed \(C_*\).
By \eqref{eq:6} the energy derivative on the original kernel is \(-I_3\).
To control the quadratic remainder in this window we estimate derivatives on the much larger scale \(d\).

On a disk of radius comparable to \(d\) about \(\lambda_d\) the estimates of \sect{3}, including \eqref{eq:8}, bound the variation of the original form by \(O(d)\).
Cauchy's estimate on a smaller disk bounds its first derivative by a constant and its second by \(O(1/d)\).
The twist change has derivative \(O(q/d)\) there by the uniform complex-energy version of \eqref{eq:9}.
Combining the energy variation with the elimination error, we obtain the full reduced matrix in the smaller window,
\[
          -\Delta I_3+\beta_d(1-\cos(2\pi\tau))vv^t+O(q^2/d).
\]

In view of \eqref{eq:9} and \eqref{eq:43}, \(\beta_d\sim64d^2 Q/\pi^4\).
On \(|\Delta|=q\) the matrix is \(-\Delta I_3+o(q)\) uniformly in \(\tau\).
Linear interpolation to \(-\Delta I_3\) preserves invertibility on that circle, giving exactly three zeros inside with multiplicity.
Even at a quarter turn, however, the bound \(O(q^2/d)\) is too large to resolve the two shifts of order \(d^2 Q^2\).

\subsection{The second harmonic and uniformity in the angle}\label{sec:10.4}

At \(\lambda_d\) the bound \(O(q^2/d)\) for the Schur correction allows a coupling of order \(q\) on each side of the complementary inverse.
On the two-dimensional space where we need the finer estimate, symmetry reduces both couplings to \(O(q^2)\).
Indeed, two commuting involutions survive every twist of \(AB\).
The half turns induced by \((CD)\) commute with the gluing \(x\mapsto\tau-x\) modulo one.
The transposition \((AB)\) exchanges the banks preserving their labelled coordinates, and the gluing is its own inverse.
All other cuffs retain the original identifications.

We use complements invariant under both permutations and simultaneous seam reflection, which carries \(\tau\) to \(-\tau\).
Indexing the negative and positive spaces of \((CD)\) by \(j=1,2\), respectively, separates the traces at \(AB\) into odd and even frequencies.
This restriction holds on the complements too, so the first harmonic cannot enter the Schur correction on the second sector.

In the original kernel the first sector is the line through \(v\).
The second is a plane in \(W\) on which the remaining involution \((AB)\) distinguishes the two orthonormal vectors
\[
             (1,-1,0,0)/\sqrt2,\quad (1,1,-1,-1)/2.
\]
The transposition \((AB)\) reverses the first vector and fixes the second.
All three lines therefore have distinct joint characters, making the Schur matrix diagonal in this fixed basis at every twist and all nearby energies.

For the second cosine trace columns \(a,b\) on \(A,B\) in the displayed basis, \eqref{eq:43} gives
\[
 \frac{a}{d}\longrightarrow\frac{e^{-4\pi Y}}{\pi^{5/2}}
                      \binom{-\sqrt2}{-4},\qquad
 \frac{b}{d}\longrightarrow\frac{e^{-4\pi Y}}{\pi^{5/2}}
                      \binom{\sqrt2}{-4}.
\]
We denote by \(M_j\) the contribution of the first allowed positive mode to the compression at \(\lambda_d\), with the factor \(s_j\) removed, so
\[
 M_1=\beta_d,\qquad M_2=c_2(ab^t+ba^t).
\]
For the two limiting columns, after removing the common height and normalization factors, the symmetrized product is
\[
 \binom{-\sqrt2}{-4}(\sqrt2,-4)+
 \binom{\sqrt2}{-4}(-\sqrt2,-4)=\operatorname{diag}(-4,32).
\]
Since \(c_2\sim8\pi q^2\) by \eqref{eq:9}, the height factors cancel and
\[
 M_1/D_1\longrightarrow64,\qquad
 M_2/D_2\longrightarrow\operatorname{diag}(-32,256).
\]

An angle approaching a half turn can make \(s_2\) arbitrarily small.
We therefore retain the angular factors before estimating the Schur correction.
Each positive frequency \(n\) in sector \(j\) is a multiple of \(j\), so a geometric sum gives
\[
 |e^{2\pi i n\tau}-1|\le (n/j)\sqrt{2s_j},\qquad
 1-\cos(2\pi n\tau)\le (n/j)^2s_j .
\]

By \eqref{eq:9} and the trace bound, summing the first estimate gives a form change \(O(q^j\sqrt{s_j})\) on the entire sector, uniformly on the complex energy disk of radius comparable to \(d\).
Its energy derivative on a smaller disk is \(O(q^j\sqrt{s_j}/d)\).

On the original kernel the sine traces vanish, so the second estimate applies to the compression at \(\lambda_d\).
After \(n=j\) the next possible index is at least \(2j\), giving \(s_jM_j+O(q^{2j}s_j)\) for this compression of the change.

At the untwisted base point both blocks coupling the kernel to the complement vanish.
They are now \(O(|\Delta|+q^j\sqrt{s_j})\), and the complement retains its \(O(1/d)\) inverse by a Neumann series.
Together with the energy estimates of \sect{10.3} this gives the reduced matrix in sector \(j\),
\[
 K_j(\Delta,\tau)=-\Delta I+s_jM_j+
 O\!\left(\frac{(|\Delta|+q^j\sqrt{s_j})^2}{d}\right),
 \qquad |\Delta|\le C_* q^j .
\]
If \(s_j=0\), every gluing phase in this sector is unchanged and the original eigenspace persists exactly.

\begin{proof}[Conclusion of the proof of Proposition~\ref{twist}]
To prove monotonicity we need a derivative estimate in \(s_j\) even at the endpoints, where \(ds_j/d\tau\) vanishes.
We continue just the transmission terms to a fixed complex strip \(|\Im\tau|<\eta\), with phases \(e^{\pm2\pi i n\tau}\).
The decay in \eqref{eq:9} absorbs \(e^{2\pi n\eta}\) in a geometric series, so the form change in sector \(j\) remains \(O_\eta(q^j)\) and the compression beyond its first allowed term is \(O_\eta(q^{2j})\).

The symmetries extend by holomorphy, and each diagonal equation now reads
\[
 0=-\Delta+s_j m+O_\eta(q^{2j}/d),\qquad |\Delta|\le q^j,
\]
where \(m\) is the corresponding diagonal entry of \(M_j\).
Since \(m=O(D_j)=o(q^j)\), Rouch\'e gives one simple zero in this disk, holomorphic in \(\tau\), for each character.
Together they exhaust the three roots counted in \sect{10.3}.

The zero for each character is even by seam reflection and has period \(1/j\) by the allowed frequencies.
It therefore descends to a holomorphic function of \(s_j\) on a fixed neighborhood of \([0,2]\).
Away from the endpoints the two inverse branches of the cosine differ by reflection modulo the period.
At either endpoint the Taylor series in the angle about the critical point is even, so the descent extends across the branch point.

On this neighborhood \(\Delta-s_j m=O_\eta(q^{2j}/d)\), and Cauchy's estimate gives
\[
 \frac{d\Delta}{ds_j}=m+O_\eta(q^{2j}/d)=m+o(D_j)
 \qquad(0\le s_j\le2).
\]
Integration from \(s_j=0\) gives the uniform shifts even for arbitrarily small \(s_j\).
Since \(s_2=2(1+\cos(2\pi\tau))s_1\le4s_1\) and \(D_2/D_1=Q\to0\), the first-sector shift dominates whenever the second sector has a positive shift.

At a half turn \((s_1,s_2)=(2,0)\), so precisely the two even-frequency lines stay fixed.
At a quarter turn \((s_1,s_2)=(1,2)\), giving the three coefficients in Proposition~\ref{twist}.
\end{proof}

\section{Transverse multiple first eigenvalues}\label{sec:11}

The hypersurface cover in \sect{1.2} bounds the Hausdorff dimension of \(\mathcal E_g\) by \(6g-7\).
For a lower bound we need a family of surfaces on which a multiple eigenvalue persists as the symmetries disappear.

The tetrahedron suggests how to construct such a family.
Its six edge weights give exactly the six independent entries of a symmetric form on the three-dimensional first positive eigenspace of the graph.
If this freedom survives passage to the surface, we can adjust the lengths to keep the cluster matrix scalar while using the twists to destroy every symmetry.

Colbois and Colin de Verdi\`ere \cite[\S VI and Remark~VII.5]{CCV} constructed surfaces with high first-eigenvalue multiplicity by a complete graph and topological stability, and observed that suitable twists allow the isometry group to be trivial, which already answers the question later posed in \cite{Claudius}.
Here we resolve the vertices of the same graph into pants and control the differential of the full cluster matrix with respect to the joining lengths while preserving the prescribed eigenvalue and multiplicity.
This gives transversality within the fixed-curvature family, a conclusion that would not follow from transversality for all metrics or in a conformal class as studied in \cite{GK}.

{\interlinepenalty=10000
\begin{proposition}\label{crossings}
Let \(g\ge3\), \(k\ge2\) and \(k(k-1)/2\le g\).
For every sufficiently small \(\lambda_*>0\) there is \(X\in\mathcal T_g\) with trivial full isometry group whose first positive eigenvalue is \(\lambda_*\) with multiplicity exactly \(k\).
At \(X\) the matrix of this cluster in a local real orthonormal frame is a submersion to the real symmetric \(k\times k\) matrices.
In a neighborhood of this \(X\) the locus where the first positive eigenvalue has multiplicity \(k\) is a real analytic submanifold of codimension \(k(k+1)/2-1\).
In particular
\[
                6g-8\ \le\ \dim_{\rm H}\mathcal E_g\ \le\ 6g-7 .
\]
\end{proposition}
\par}

For \(k\ge3\) we shall construct a regular zero of a graph Schur complement and continue it to a surface.
This requires control of the derivative of the graph approximation in the edge lengths.
The double crossing will then follow by moving just one level of a triple crossing.

\subsection{Differentiating the graph limit}

On a fixed trivalent pants graph we start with zero twists and independent lengths \(d b_e\), \(b_e>0\).
The weighted graph Laplacian \(\mathcal L_b\) has form \(\sum_{e=ij} b_e(x_i-x_j)^2\), counting edges with multiplicities.
We need the graph approximation locally uniformly for positive \(b\) and bounded \(z\), including its first derivatives in these variables.
For the reduction \(K_{d,b}\) to the piece constants of \sect{3.3} it takes the form
\begin{equation}\label{eq:weighted}
 \frac{\pi}{d}K_{d,b}\left(\frac{d z}{2\pi^2}\right)
              =\mathcal L_b-z I+o(1).
\end{equation}
For real lengths \eqref{eq:weighted} follows edge by edge from \eqref{eq:10}.
To justify differentiation of the \(o(1)\) term we extend the estimate to a small complex disk about each positive \(b_e\).

On one collar of length \(\ell=d b_e\) we rescale the conformal interval by \(L=\pi/\ell-2Y\), \(y=Y+Lx\), \(0\le x\le1\).
Then \(\Re L\asymp |L|\asymp d^{-1}\) and, for \(x_*=\min(x,1-x)\),
\[
 |V_\ell(Y+Lx)|\le C d^2/(d+x_*)^2 .
\]
Indeed the real part of the sine argument runs linearly from \(dY\Re b_e\) to \(\pi-dY\Re b_e\).

For the mean, the Dirichlet Green kernel on the unit interval is bounded by \(\min(x',1-x')\) in the integration variable.
Its product with \(L^2 V_\ell\) therefore has norm \(O(1+|\log d|)\) on bounded functions.
At \(\lambda=O(d)\) the endpoint solutions are uniformly \(o(1)\) from the affine solutions.

The derivative pairing in energy uses the weight \(L V_\ell\,dx\), of bounded total variation.
By symmetry and the primitive \(-\ell\cot(\ell y)\) it concentrates at the two endpoints with mass tending to \(1/Y\) at each.
This gives the expansion of \sect{3.2} for the mean map throughout the complex disks.

For \(\omega>0\) the hyperbolic sine formula for the free Dirichlet inverse on \([0,1]\) gives
\[
 |G_\omega(x,x')|\le \frac{C}{\omega |L|}
           \exp\!\bigl(-\omega\Re L\,|x-x'|\bigr).
\]
Applied to \(\lambda L^2 V_\ell\), this inverse costs \(O(d/\omega^2)\) in supremum norm, with one endpoint derivative \(L^{-1}\partial_x\) costing an extra factor \(O(\omega)\).
Since the free endpoint solutions are bounded, the positive-mode maps are
\[
             -\omega I+O(d/\omega+\omega e^{-c\omega/d})
\]
uniformly, with holomorphic dependence given by the convergent inverse series.

The core coefficients of \sect{2} and the complementary inverse stay in fixed neighborhoods of their limits.
Only the means and the mass couple to constants, so the constant-to-complement blocks remain \(O(d)\).
The calculation of \eqref{eq:10} gives \eqref{eq:weighted} on complex polydisks, and Cauchy's estimate gives the derivatives.

\subsection{The complete graph inside a pants graph}

For \(k\ge3\) we replace each vertex \(i\) of \(K_{k+1}\) by a connected block of \(h_i\) trivalent vertices with \(k\) free ends.
The genus requires \(\sum_i h_i=2g-2=:H\).
Trees with \(k-2\) vertices each leave \(2g-k(k-1)\) vertices unused, an even nonnegative number.
We can add two at a time on a free end by joining the new pair by two edges and leaving one end free.
Joining the blocks once per pair according to \(K_{k+1}\) now gives a connected pants graph of genus \(g\).

We give every internal edge weight \(R\) and the edges between blocks variable weights \(c_{ij}\).
Large \(R\) forces the low graph modes to be nearly constant on each block.
Once \(R\) is fixed, the estimate \eqref{eq:weighted} applies as \(d\to0\) to all cuffs, including those of length \(dR\).

For \(g=k=3\) each block is a single vertex, \(H=4\), and the reference weights below are all \(1/4\).
The actual cuff length is then \(d/4\) in the scaling of \eqref{eq:weighted}, giving the same leading eigenvalue \(d/(2\pi^2)\) as in \sect{10} for that cuff length.

In general the squared Euclidean norm on block constants is \(\sum_i h_i x_i^2\).
At \(c_{ij}^0=h_i h_j/H\) the edge form is
\[
 \sum_{i<j} c_{ij}^0(x_i-x_j)^2
      =\sum_i h_i x_i^2-H^{-1}\left(\sum_i h_i x_i\right)^2 .
\]
Thus at \(z=1\) the compression of \(\mathcal L_b-zI\) to block constants has kernel
\(W=\{x:\sum h_i x_i=0\}\).
The \(k(k+1)/2\) edge forms \((x_i-x_j)^2\) restrict to a basis of symmetric forms on \(W\).
Indeed, a linear combination vanishing there vanishes on all block constants by translation invariance, and its mixed coefficients recover every weight.

To pass to finite \(R\) we eliminate \(W^\perp\) in the full vertex space at \(z=1\).
The global constant has shifted eigenvalue \(-1\).
On vectors of zero sum within each block the compression is \(R\) times a positive definite matrix plus a bounded perturbation from the joining edges and the shift.
Its inverse is \(O(R^{-1})\), and its coupling to \(W\) stays bounded.
For singleton blocks there are no within-block fluctuations to eliminate.

Consequently the Schur form on \(W\) extends analytically to \(1/R=0\), with limit the compression above.
Since the edge forms give a basis, the implicit function theorem supplies, for large fixed \(R\), positive weights \(c\) near \(c^0\) making the Schur form zero with invertible differential in \(c\).
By inertia the graph then has just one eigenvalue below \(1\), the simple zero, and exactly \(k\) at \(1\).

\begin{proof}[Passage to the surface and proof of Proposition~\ref{crossings}]
With \(R\) fixed, we eliminate the same complement at \(z=1\) in the surface reduction \eqref{eq:weighted}.
The resulting map from the \(k(k+1)/2\) joining weights to symmetric forms on \(W\) is \(C^1\)-close to the graph map near its regular zero.
In the local coordinates supplied by the graph map, the surface map is therefore \(C^1\)-close to the identity on a small closed ball about zero.
Subtracting the surface map from the identity gives a contraction of this ball into itself, whose fixed point is a regular zero of the surface map.

For \(d=2\pi^2\lambda_*\) the resulting surface has a \(k\)-dimensional kernel at \(\lambda_*\).
On a circle in \(z\) centered at zero of radius just larger than \(1\), enclosing no further graph level, \eqref{eq:weighted} counts exactly \(k+1\) roots for small \(d\).
The constant supplies the only other root, so \(\lambda_*\) is first positive.

To identify the differential with that of the cluster matrix, we lift a basis of \(W\) through both complementary eliminations and the collar equations at \(\lambda_*\).
The final scaled Schur form \(S\) on these lifts is energy minus \(\lambda_*\) times mass, multiplied by \(\pi/d\).
At the zero the lifts are eigenfunctions, so derivatives of the lifts pair to zero against the shifted form.
The same cancellation holds in a real analytic orthonormal frame of the isolated cluster.

If \(M\) is the cluster matrix in this frame and \(U\) the invertible matrix of the lifts in the frame at the zero, then
\[
                \partial_c S=(\pi/d)\,U^t(\partial_c M)U .
\]
These variations change positive lengths with \(d\) fixed, so \(\partial_c M\) is onto already in the zero-twist family.
The implicit function theorem now lets us specify all twists sufficiently close to zero and adjust \(c\) so that \(M=\lambda_*I\), preserving surjectivity.

For small \(d\) the cuffs are the only short simple closed geodesics, since any other such geodesic crosses a cuff and the collar widths tend to infinity \cite[Chap.~4]{B}.
An isometry therefore permutes the pants and their seams.
On each bank we measure arclength in turns in the induced boundary orientation, taking as origins seam feet matched at zero twist.
The other feet are half a turn away and the gluing is \(x+y=\tau_e\bmod 1\).

On each bank an isometry acts by \(x\mapsto\varepsilon x+a\), with \(a\in\frac12\mathbb Z\) and \(\varepsilon\) its global orientation sign.
Even if it exchanges the banks, the image edge \(f\) must satisfy
\(\tau_f\equiv\varepsilon\tau_e\bmod\frac12\).
For distinct, sufficiently small twists in \((0,1/8)\) this forces \(\varepsilon=1\) and fixes every edge.

Fixing all edges also fixes every vertex.
Two vertices incident to the same three edges would form a component of their own in our connected loopless graph with at least four vertices.
On each pair of pants the isometry fixes each boundary and each seam, hence is the identity.
The strict twist and shortness conditions persist in a neighborhood.

For \(k=2\) we start from the triple crossing, available for every \(g\ge3\).
In a sufficiently small neighborhood the isometry group remains trivial, the triple cluster remains isolated and its matrix map is still a submersion.
We can therefore realize
\[
              \operatorname{diag}(\lambda_*,\lambda_*,\lambda_*+\delta)
\]
for every sufficiently small \(\delta>0\).
At this matrix the differential for the isolated lower pair is the upper \(2\times2\) compression of the full differential, since frame derivatives cancel on the double eigenspace.
This compression is again surjective.

The scalar matrices have codimension \(k(k+1)/2-1\), giving the local multiplicity locus by the submersion theorem.
For \(k=2\) its dimension is \(6g-8\), which together with \sect{1.2} gives both bounds.
\end{proof}

\section{What one twist can detect}\label{sec:12}

In Proposition~\ref{twist} we prescribed the cuff \(AB\) and followed one triple cluster.
The first harmonic vanishes on the two-plane fixed by \((CD)\).
At a half turn every even mode returns to its original value, so a double eigenvalue survives despite the strict margin in \eqref{eq:39}.
Even at a quarter turn the whole-space error \(O(q^2/d)\) would obscure the pair, whereas the sector error \(O(q^4/d)\) resolves it.

A prescribed nonseparating curve can preserve multiplicities for \emph{every} twist.
For example, let \(\gamma\) be a nonseparating simple closed geodesic on a closed genus-two surface.
Primitivity of \([\gamma]\) gives, for each \(n\ge3\), a homology map to \(\mathbb Z/n\) sending \([\gamma]\) to \(1\).
The corresponding cyclic cover has genus \(n+1\).
The full lift of \(\gamma\) is one curve, and its complement is connected since a boundary loop of the cut surface still maps to a generator.

In a common oriented arclength coordinate the deck generator translates the two banks equally, so it commutes with every twist gluing.
For any nonreal character, projecting bumps supported in the disjoint lifts of an evenly covered disk gives an infinite-dimensional character space.
This space is invariant under the compact resolvent and hence contains eigenfunctions at infinitely many distinct energies.
Complex conjugation gives an independent eigenfunction at each such energy in the conjugate space.

In the cyclic cover the twist curve was specified in advance.
If we prescribe a finite spectral window first, the Taylor expansion of the cluster discriminant at each repeated level gives a proper algebraic cone of initial velocities to avoid.
Nonseparating curves supply directions outside any finite union of these cones.

\begin{corollary}\label{directions}
Fix \(g\ge3\) and \(X\in\mathcal T_g\).
For every finite \(B>0\) there is a nonseparating simple closed geodesic on \(X\) such that all eigenvalues in \([0,B]\) are simple at every sufficiently small nonzero twist along it.
The projective classes of such curves are dense in projective measured lamination space.
If \(X\) has only finitely many repeated levels, one such curve gives simple entire spectrum outside a countable set of real twists.
For arbitrary \(X\) the entire-spectrum conclusion holds along the earthquake of every measured lamination in a residual set.
\end{corollary}

\begin{proof}
For each repeated level of \(X\) the discriminant of its full isolated cluster from \sect{1.2} is a nonzero germ by Theorem~\ref{main}.
Let \(P\) be its first nonzero homogeneous Taylor term, of degree \(j\).
Along an analytic arc with initial velocity \(v\) the discriminant is \(t^jP(v)+O(t^{j+1})\), so its zero at the origin is isolated whenever \(P(v)\ne0\).
This is the directional argument of \cite[\S 2]{PW} applied to compact clusters.

The infinitesimal earthquake map from measured laminations to \(T_X\mathcal T_g\) is a positively homogeneous homeomorphism, and earthquake paths are real analytic \cite[Theorem~1 and Proposition~2.6]{Ker}.
A weighted simple closed curve gives a reparametrized twist.
Nonseparating simple curves are projectively dense by minimality of the mapping class group action \cite[Theorem~6.19]{FLP}.
One can also see this from density of weighted simple curves by approximating any separating curve projectively with high Dehn twists about it of an intersecting nonseparating curve.

For a cutoff in a spectral gap above \(B\), the repeated levels below the cutoff exclude only finitely many homogeneous polynomial zero sets.
By homogeneity the remaining directions give an open dense set in projective measured lamination space, so the nonseparating curves it contains are still dense there.
For each such curve continuity keeps the clusters apart and the cutoff in a gap for small time, while the discriminants split all repeated levels at every sufficiently small nonzero twist.

If \(X\) has only finitely many repeated levels, one curve can meet all the conditions simultaneously.
In general the countably many exclusions leave a residual set of measured laminations.
On any path meeting all the conditions, a repeated germ anywhere would continue back by \sect{1.1} to a repetition at \(X\), contradicting its isolation there.
Analytic labelling leaves only countably many coincidences.
\end{proof}

For a surface with infinitely many repeated levels the last density argument breaks down.
The projective classes of simple curves themselves form a countable set, so a residual set of directions could miss every one of them.
This leaves the following question, for which a single point of simple spectrum on the chosen twist line would suffice by \sect{1.1}.

For every \(g\ge3\) and \(X\in\mathcal T_g\), does there exist a nonseparating simple closed geodesic on \(X\) such that, outside a countable set of real twist parameters, the entire scalar spectrum along that twist is simple?

\section*{Scope of the finite checks}
The accompanying Python program checks the characteristic polynomials and rank-one cancellation in \sect{1}, finite instances of the four-sheet construction and path Laplacian, and truncated collar series, Wronskians and jump identities at sample parameters.
For \sects{7}{8} it tests root-of-unity averages, finite reflection words, Schur determinant ratios, factor comparisons and the fourth-order root expansion for \(A_c\).
For \sects{10}{11} it checks the first modular coefficients and leading twist matrices, samples the angular inequalities, and tests a rational transmission model and weighted graph forms with their edge differentials.

{\interlinepenalty=10000
The proofs of the polygon assertion, Theorem~\ref{main}, Propositions~\ref{separation}, \ref{twist} and~\ref{crossings}, and Corollary~\ref{directions} are analytic.
The finite checks do not establish the sectorial bounds, the nonvanishing as a germ in \eqref{eq:30} or the separation of convergent germs for arbitrary multiplicities.
The uniform estimate \eqref{eq:38}, the spectral asymptotics and the passage from graphs to surfaces likewise require analytic arguments.
\par}

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}